\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,longtable}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\CC}{\mathbb C}

\newcommand{\Qbar}{\overline{\QQ}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\spn}{\operatorname{span}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\AR}{\operatorname{AR}}
\newcommand{\GR}{\operatorname{GR}}
\newcommand{\SR}{\operatorname{SR}}
\newcommand{\PR}{\operatorname{PR}}
\newcommand{\bias}{\operatorname{bias}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\Fb}{\overline{\mathbb F}_q}
\newcommand{\FF}{\mathbb F}
\newcommand{\Fqm}{\mathbb F_{q^m}}
\newcommand{\A}{\mathbb A}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frob}{\varphi}

\newcommand{\cO}{\mathcal O}
\newcommand{\runs}{\operatorname{runs}}

\newcommand{\gr}{\mathrm{g}}

\title{Analytic rank of bilinear maps along finite-field extensions:\\ oscillation in order three, asymptotic periodicity,\\ and the constant $C_3$}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent
For a $3$-tensor (bilinear map) $T$ over $\Fq$ let $\AR_{\Fqm}(T)$ be its analytic rank over $\Fqm$ and $\GR(T)$ its geometric rank. Chen and Ye stated that $\AR_{\Fqm}(T)\to\GR(T)$ as $m\to\infty$; Tanaka showed that this fails for tensors of every order $d\ge 4$ and left order three open. We settle order three. The bilinear map $B((\lambda,\gamma),(u,v))=(\lambda v,\ \lambda u+\gamma v^q)$ on $\FF_{q^2}^2\times\FF_{q^2}^2$, a $4\times 4\times 4$ tensor over $\Fq$, has exactly $3q^{4m}-2q^{2m}$ zeros over $\Fqm$ for odd $m$ and $2e^5+3e^4-6e^3+2e^2$ zeros ($e=q^m$) for even $m$; its analytic rank tends to $4$ along odd $m$ and to $3=\GR$ along even $m$. The format and the geometric rank are the smallest possible: every $3$-tensor with $\GR\le 2$, or with a side of dimension at most $3$, has convergent analytic rank. In general we prove that $\AR_{\Fqm}(T)$ is asymptotically periodic in $m$: there are $N\ge1$ and integers $\delta(r)\ge0$ with $\AR_{\Fqm}(T)=\GR(T)+\delta(m \bmod N)+O(1/m)$, where $\delta(m)$ depends only on $\gcd(m,N)$ and vanishes exactly when Frobenius$^m$ fixes a top-dimensional component of the zero set. Hence the analytic rank converges if and only if a top-dimensional geometric component is defined over $\Fq$, it always converges to $\GR$ along the divisibility-directed system of extensions, and its limit points are integers between $\GR$ and the smallest side. For the family $T_k$ obtained from $\FF_{q^k}$ we compute the number of zeros over every $\Fqm$ in closed form and find the limit $2k-(k/g)\lfloor g/2\rfloor$ along $\gcd(m,k)=g$, including the intermediate gcd classes; the slice rank of $T_k$ over $\Fqm$ equals the same integer. Consequences: the best constant in $\AR_{\Fq}\le C_3\GR$ satisfies $4/3\le C_3\le 2$ for every $q$; slice rank over $\Fq$ can exceed slice rank over $\Fb$ by the factor $4/3$; Frobenius-chain constructions cannot beat $4/3$ unless their coupling map already does; and an integral $4\times4\times4$ tensor has $\AR_{\FF_p}\to 4$ for $p\equiv 3 \bmod 4$ and $\to 3$ for $p\equiv 1\bmod 4$, so the $\liminf$ over primes of Kopparty, Moshkovitz and Zuiddam cannot be a limit. We also compute the exact analytic rank over every $\FF_{2^m}$ of all eleven types of $2\times2\times n$ tensors over $\FF_2$, and give order-$d$ oscillating tensors with all inputs of dimension $4$.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Analytic rank and geometric rank}

Let $\Fq$ be a finite field and let $T$ be a $3$-tensor over $\Fq$, which we write as a bilinear map
\[
B\colon \Fq^a\times\Fq^b\longrightarrow \Fq^c .
\]
For a finite extension $E/\Fq$ let $Z(E)=\{(x,y)\in E^a\times E^b:\ B(x,y)=0\}$. The \emph{analytic rank} of $T$ over $E$ is
\[
\AR_E(T)=(a+b)-\log_{|E|}\#Z(E),
\]
equivalently $-\log_{|E|}$ of the bias $\mathbb E_{x,y,z}\,\chi(\langle B(x,y),z\rangle)$ for a nontrivial additive character $\chi$ of $E$. It was introduced by Gowers and Wolf \cite{GowersWolf} for multilinear forms and developed by Lovett \cite{Lovett}, Kazhdan and Ziegler \cite{KazhdanZiegler}, Janzer \cite{Janzer}, Mili\'cevi\'c \cite{Milicevic}, Cohen and Moshkovitz \cite{CohenMoshkovitzDuke,CohenMoshkovitzBilinear}, Adiprasito, Kazhdan and Ziegler \cite{AKZ} and Moshkovitz and Zhu \cite{MoshkovitzZhuQuasi}, among others; it is the quantity that measures how far a multilinear form is from equidistribution \cite{GreenTao,BHHKK}, and it is closely tied to Schmidt rank \cite{Schmidt,AKZ}. Chen and Ye have also studied the geometry of multilinear varieties over infinite fields \cite{ChenYeInf}, and degenerate geometric rank has been studied in \cite{DPW}. The \emph{geometric rank} of Kopparty, Moshkovitz and Zuiddam \cite{KMZ} is the codimension
\[
\GR(T)=(a+b)-\dim Z_{\Fb}
\]
of the zero variety over an algebraic closure. Both are invariant under permuting the three slots \cite[Theorem~3.2]{KMZ}, both are bounded by the slice rank (\cite[Theorem~1.7]{Lovett}, \cite[Theorem~4.1]{KMZ}), and the two are equivalent up to constants depending on the order: Chen and Ye \cite[Proposition~4.4]{ChenYe}, Baily and Lampert \cite[Theorem~2.5]{BailyLampert} and Moshkovitz and Zhu \cite{MoshkovitzZhuUniform} prove inequalities $c\,\GR\le\AR\le C\,\GR$; for $3$-tensors, Baily and Lampert's bound gives $\AR_{\Fq}(T)\le 2\GR(T)$.

How does $\AR_{\Fqm}(T)$ behave as $m$ grows? Chen and Ye \cite[Theorem~4.3]{ChenYe} state that $\lim_{m\to\infty}\AR_{\Fqm}(T)=\GR(T)$ for every tensor. Recently Tanaka \cite{Tanaka} constructed, for every order $d\ge4$, tensors for which the sequence has no limit, and located the gap in the proof: the Lang--Weil estimate needs a top-dimensional component that is geometrically irreducible and defined over $\Fqm$, while Frobenius may permute the top-dimensional components. Tanaka's construction realises an integrality gap between fractional and integral covers of a partite hypergraph \cite{AHK}; in order three the hypergraph is a bipartite graph, where K\H{o}nig's theorem closes the gap, and the question for bilinear maps was left open. For the best constant $C_3$ in $\AR_{\Fq}\le C_3\GR$ for $3$-tensors over a fixed field, Tanaka's results give $C_3\ge1$ \cite[Corollary~1.3(i)]{Tanaka}, and Baily and Lampert's bound gives $C_3\le2$.

\subsection{Main results}

Our first theorem describes the sequence $\AR_{\Fqm}(T)$ completely up to $o(1)$. Write $\Frob$ for the $q$-power Frobenius acting on $Z_{\Fb}$ and call an irreducible component of $Z_{\Fb}$ of maximal dimension a \emph{top component}.

\begin{mainthm}[Asymptotic periodicity; Theorems~\ref{thm:periodic} and~\ref{thm:dichotomy}]\label{mainA}
Let $T$ be a $3$-tensor over $\Fq$. There are an integer $N\ge1$, a function $\delta\colon\ZZ/N\to\ZZ_{\ge0}$ and a function $\kappa\colon\ZZ/N\to\ZZ_{\ge1}$ such that
\[
\AR_{\Fqm}(T)=\GR(T)+\delta(m)-\log_{q^m}\kappa(m)+O\big(q^{-m/2}\big)\qquad(m\ge1).
\]
Moreover $\delta(m)$ and $\kappa(m)$ depend only on $\gcd(m,N)$, the function $\delta$ is non-increasing along divisibility, and $\delta(m)=0$ if and only if $\Frob^m$ fixes some top component. Consequently:
\begin{enumerate}
\item $\AR_{\Fqm}(T)$ converges as $m\to\infty$ if and only if some top component is defined over $\Fq$; the limit is then $\GR(T)$;
\item if no top component is defined over $\Fq$, then $\liminf\AR_{\Fqm}(T)=\GR(T)$ and $\AR_{\Fqm}(T)\ge\GR(T)+1-O(1/m)$ for every $m$ coprime to $N$;
\item $\AR_{\FF_{q^{m}}}(T)\to\GR(T)$ along any sequence of $m$ that is eventually divisible by every integer, for instance $m=n!$; so the limit theorem holds along the divisibility-directed system of extensions;
\item the set of limit points of $(\AR_{\Fqm}(T))_m$ is a finite set of integers in $[\GR(T),\min(a,b,c)]$ containing $\GR(T)$.
\end{enumerate}
\end{mainthm}

Part~(2) with $\liminf$ is Tanaka's Remark~1.4 \cite{Tanaka}, as the analogue of \cite[Theorem~8.1]{KMZ}; part~(3) answers the point left open at the end of that remark. The order-three question is now a question about the existence of a rational top component, and the answer is negative.

\begin{mainthm}[Order-three oscillation; Theorem~\ref{thm:T2}]\label{mainB}
Let $K=\FF_{q^2}$, $\bar v=v^q$, and let $T_2$ be the $\Fq$-bilinear map
\[
B\colon K^2\times K^2\to K^2,\qquad B\big((\lambda,\gamma),(u,v)\big)=(\lambda v,\ \lambda u+\gamma\bar v),
\]
a $4\times4\times4$ tensor over $\Fq$. With $e=q^m$,
\[
\#Z(\Fqm)=\begin{cases}3e^4-2e^2,& m \text{ odd},\\ 2e^5+3e^4-6e^3+2e^2,& m\text{ even}.\end{cases}
\]
Hence $\AR_{\Fqm}(T_2)=4-\log_e(3-2e^{-2})\to4$ along odd $m$ and $\AR_{\Fqm}(T_2)=3-\log_e(2+3e^{-1}-6e^{-2}+2e^{-3})\to3$ along even $m$, while $\GR(T_2)=3$. The zero variety has exactly two top components and Frobenius swaps them.
\end{mainthm}

So Theorem~4.3 of \cite{ChenYe} fails for bilinear maps over every finite field, and Tanaka's no-limit phenomenon holds in every order $d\ge3$. The example is as small as it can be.

\begin{mainthm}[Minimality; Theorems~\ref{thm:gr2}, \ref{thm:sides} and Corollary~\ref{cor:444}]\label{mainC}
If $\GR(T)\le2$, or if one of $a,b,c$ is at most $3$, then $Z_{\Fb}$ has a top component defined over $\Fq$ and $\AR_{\Fqm}(T)\to\GR(T)$. Every oscillating $3$-tensor has all three sides of dimension at least $4$ and $3\le\GR(T)\le\min(a,b,c)-1$. Every oscillating tensor of format $4\times4\times4$ has $\GR=3$ and its analytic rank has exactly the two limit points $3$ and $4$.
\end{mainthm}

In particular all matrix pencils ($2\times b\times c$ tensors) and all $3\times b\times c$ tensors converge.

\subsection{Frobenius chains}

The tensor $T_2$ is the case $k=2$ of a family. For $K=\FF_{q^k}$ and $\sigma(v)=v^q$ let $T_k$ be the $2k\times2k\times2k$ tensor $B((\lambda,\gamma),(u,v))=(\lambda v,\lambda u+\gamma\sigma(v))$ on $K^2\times K^2$. More generally, for an $\Fq$-bilinear map $\Gamma$ we consider the \emph{gated chain}
\[
T_{\Gamma,k}\colon\ B\big((\lambda,\gamma),(u,v)\big)=\big(\lambda v,\ \lambda u+\Gamma(\gamma,\sigma(v))\big),
\]
in which the scalar $\lambda$ ``gates'' the coupling $\Gamma$ between a coordinate and its Frobenius conjugate. Over $\Fqm$ these tensors split into a cyclic chain of $g=\gcd(m,k)$ sites over the field $\FF_{q^{\mathrm{lcm}(m,k)}}$, and everything can be computed.

\begin{mainthm}[Theorems~\ref{thm:chaincount}, \ref{thm:chainGR}, \ref{thm:Tk} and~\ref{thm:SRTk}]\label{mainD}
Let $k\ge1$, $e=q^m$, $g=\gcd(m,k)$ and $Q=e^{k/g}$. Then
\[
\#Z_{T_k}(\Fqm)=P_g(Q),\qquad P_g(Q)=\sum_{S\subseteq\ZZ/g}(Q-1)^{g-|S|}\,Q^{\,g+2|S|-2\gr(S)}\,(2Q-1)^{\gr(S)},
\]
where $\gr(S)$ is the number of $i\in S$ with $i+1\in S$. Consequently
\[
\lim_{\substack{m\to\infty\\ \gcd(m,k)=g}}\AR_{\Fqm}(T_k)=2k-\frac kg\Big\lfloor\frac g2\Big\rfloor,
\qquad \GR(T_k)=2k-\Big\lfloor\frac k2\Big\rfloor ,
\]
the top components of $T_k$ are defined over $\FF_{q^2}$ when $k$ is even and over $\FF_{q^k}$ (and no smaller field) when $k\ge3$ is odd, and the slice rank of $T_k$ over $\Fqm$ is exactly $2k-(k/g)\lfloor g/2\rfloor$ for every $q$ and $m$.
\end{mainthm}

For general gated chains we compute $\#Z(\Fqm)$ in closed form in terms of $\#Z_\Gamma$ and prove $\GR(T_{\Gamma,k})=\min_S\big[n(k-|S|)+|S|+\gr(S)\,\GR(\Gamma)\big]$ with $n$ the number of $y$-coordinates per site (Theorem~\ref{thm:chainGR}).

\subsection{The constant \texorpdfstring{$C_3$}{C3} and slice rank}

\begin{mainthm}[Theorems~\ref{thm:C3}, \ref{thm:barrier} and Corollary~\ref{cor:SRratio}]\label{mainE}
\begin{enumerate}
\item For every $q$ and every $\varepsilon>0$ there is a $3$-tensor $T$ over $\Fq$ with $\AR_{\Fq}(T)>(4/3-\varepsilon)\GR(T)$. Hence $4/3\le C_3(q)\le2$ for every $q$.
\item For every $q$ and $\varepsilon>0$ there is a $3$-tensor with $\SR_{\Fq}(T)>(4/3-\varepsilon)\SR_{\Fb}(T)$; the slice rank of $T_k$ ($k$ even) is $2k$ over $\Fq$ and $3k/2$ over $\FF_{q^2}$ and over $\Fb$.
\item Gated chains do not bootstrap: for every $\Gamma$ and $k$,
\[
\AR_{\Fq}(T_{\Gamma,k})\le\max\Big\{\tfrac43,\ \tfrac{\AR_{\FF_{q^k}}(\Gamma)}{\GR(\Gamma)}\Big\}\cdot\GR(T_{\Gamma,k}).
\]
\end{enumerate}
\end{mainthm}

Part~(1) improves Tanaka's lower bound $C_3\ge1$ (his Corollary~1.3(i) at $s=2$). Part~(2) gives the lower bound $4/3$ for the constants in the slice-rank stability statements of Chen and Ye \cite[Proposition~5.4]{ChenYe}, \cite[Corollary~7.4]{ChenYePR} and for the constant in $\SR_{\Fq}\le C\,\GR$ (Cohen and Moshkovitz prove $C\le 3$ over perfect fields \cite[Theorem~3.1]{CohenMoshkovitzBilinear}).

\subsection{Primes instead of extensions}

Kopparty, Moshkovitz and Zuiddam proved that for a tensor $T$ over $\ZZ$, $\liminf_p\AR_{\FF_p}(T)=\GR(T)$, with the $\liminf$ over primes \cite[Theorem~8.1]{KMZ}. The construction above lifts to rings of integers of cyclic number fields, and Frobenius at $p$ replaces Frobenius of $\Fqm$.

\begin{mainthm}[Theorem~\ref{thm:primes}]\label{mainF}
Let $T$ be the integral $4\times4\times4$ tensor $B((\lambda,\gamma),(u,v))=(\lambda v,\lambda u+\gamma\bar v)$ on $\ZZ[i]^2\times\ZZ[i]^2$. For every odd prime power $e$,
\[
\#Z(\FF_e)=\begin{cases}3e^4-2e^2,& e\equiv3\pmod 4,\\ 2e^5+3e^4-6e^3+2e^2,& e\equiv1\pmod 4,\end{cases}
\]
so $\AR_{\FF_p}(T)\to4$ along $p\equiv3\pmod4$ and $\to3=\GR(T)$ along $p\equiv1\pmod4$. More generally, for a cyclic number field of degree $k$ the analogous tensor has the limit points $2k-f\lfloor k/(2f)\rfloor$, $f\mid k$, each attained on a set of primes of density $\varphi(f)/k$.
\end{mainthm}

\subsection{Further results}

Section~\ref{sec:product} proves that if some top component (for some pair of slots) is a product of linear subspaces, then a rational linear top component exists and $\AR_{\Fqm}(T)\le\GR(T)$ for \emph{every} $m$; this is the supermodularity argument behind non-commutative rank \cite{FortinReutenauer,IQS}, and it covers every tensor that becomes monomial over $\Fb$. We explain why $T_2$ escapes it. Section~\ref{sec:types} classifies the subspaces of $M_2(\Fq)$ up to equivalence (eleven types, for every $q$) and computes the exact analytic rank over every $\Fqm$ of every $2\times2\times n$ tensor over $\Fq$. Section~\ref{sec:higher} gives, for every $d\ge4$, an order-$d$ tensor with all inputs of dimension $4$ whose analytic rank oscillates between the limits $3$ and $4$; Tanaka's smallest order-four example has inputs of dimension $225$. Section~\ref{sec:comp} records independent brute-force checks of every closed formula, and Section~\ref{sec:open} lists open problems.

Section~\ref{sec:period} also gives an explicit form of the jump: if $\Frob^m$ fixes no top component then $\AR_{\Fqm}(T)\ge\GR(T)+1-2c/(m\log_2q)$, with no implied constants (Proposition~\ref{prop:explicitjump}). Taking direct sums of the tensors $T_p$ for the first $j$ primes $p$ (Theorem~\ref{thm:limitsets}), the set of limit points of the analytic rank can be an interval of arbitrarily many consecutive integers. Section~\ref{sec:t3} works out the chain of length three, which has nine top components in three Frobenius orbits lying over minimisers of three different shapes. Section~\ref{sec:small} describes the possible top components of an oscillating tensor with a side of dimension four (Proposition~\ref{prop:shape4}). Section~\ref{sec:ranks} summarises the known relations between the ranks involved.

\subsection{How the oscillation arises}

The mechanism is easiest to see in the split model of $T_2$ over $\FF_{q^2}$. There $K\otimes\FF_{q^2}\cong\FF_{q^2}\times\FF_{q^2}$ and the conjugation becomes the swap of the two factors, so the four equations become
\[
\lambda_1v_1=0,\quad\lambda_2v_2=0,\quad \lambda_1u_1+\gamma_1v_2=0,\quad\lambda_2u_2+\gamma_2v_1=0 .
\]
Setting one of $\lambda_1,\lambda_2$ to zero frees two $y$-coordinates at the cost of one $x$-coordinate; setting both to zero frees four $y$-coordinates, but the cross terms $\gamma_1v_2$ and $\gamma_2v_1$ then claw back two of them. So the cheapest strata are the two hyperplanes $\{\lambda_1=0\}$ and $\{\lambda_2=0\}$, of value $3$, and Frobenius exchanges them. Over $\Fqm$ with $m$ odd there are no split coordinates at all: $\lambda$ is a single element of the field $\FF_{q^{2m}}$, and the only rational strata are $\{\lambda\ne0\}$ and $\{\lambda=0\}$, both of value $4$. The coupling $\gamma\bar v$ is essential: without it the tensor is monomial over $\Fb$ and converges (Proposition~\ref{prop:anatomy}).

\subsection{Conventions and relation to earlier work}

Theorem~\ref{thm:strat} (the stratification of the zero set by the rank of $M(x)$) is standard in substance; the codimension formula is implicit in \cite{KMZ}. The role of Frobenius-permuted top components is Tanaka's observation \cite[Remark~1.4]{Tanaka}. Lang--Weil \cite{LangWeil} and its explicit forms \cite{CafureMatera,LachaudRolland} are used throughout; Theorem~\ref{thm:periodic} is the specialisation to zero sets of bilinear maps of the general principle that point counts of a fixed variety along $\Fqm$ are asymptotically $\mu(m)q^{m d(m)}$ with $\mu,d$ periodic, of which the theorem of Chatzidakis, van den Dries and Macintyre \cite{CDM} is a far-reaching generalisation; we include a self-contained proof because the exact description of $\delta$ is what we use. All other results are new as far as we know. The present paper continues the author's work on tensors over finite fields and their invariants \cite{GanzInvariants,GanzSubrank}.

Throughout, $q$ is a prime power, $\Fb$ is a fixed algebraic closure of $\Fq$, $\Fqm\subset\Fb$ is the unique subfield of order $q^m$, and logarithms $\log_e$ are to base $e$.
\section{Ranks of tensors over finite fields: background}\label{sec:ranks}

This section collects the notions of rank that appear in the paper and the known relations between them, with an indication of where the field of definition enters. Nothing here is new; we include it because the results of the later sections are statements about how these relations behave as the field grows, and it is convenient to have the precise forms of the known results in one place.

\subsection{Algebraic ranks}
Let $F$ be a field and $T\in F^a\otimes F^b\otimes F^c$, viewed as a trilinear form $t(x,y,z)$ or as the bilinear map $B(x,y)=(t(x,y,e_k))_k$.

\emph{Slice rank} \cite{TaoBlog,SawinTao}: $\SR_F(T)$ is the least $r$ such that $t=\sum_{i=1}^{r}\ell_i\cdot s_i$, where each $\ell_i$ is a linear form over $F$ in one of the three groups of variables and $s_i$ is a bilinear form over $F$ in the other two. For tensors of order three slice rank coincides with partition rank, which was introduced by Naslund \cite{Naslund} for tensors of any order: for order $d$ one allows products $f_i\cdot g_i$ of multilinear forms in complementary nonempty sets of variable groups. Slice rank is the rank that controls the cap set bound of Croot, Lev and Pach \cite{CrootLevPach} and Ellenberg and Gijswijt \cite{EllenbergGijswijt} in Tao's symmetric formulation \cite{TaoBlog}, and its behaviour under direct sums is subtle: Gowers \cite[Theorem~2]{GowersDirectSum} proved additivity under direct sums in an important special case.

\emph{Strength} or \emph{Schmidt rank}: for a single form of degree $d$, the least $r$ with $f=\sum_{i\le r}g_ih_i$, $g_i,h_i$ of positive degree. Schmidt \cite{Schmidt} related it to the codimension of the singular locus (the Birch rank) over $\CC$, and this relation is the origin of the notion of geometric rank. Over any field, Baily and Lampert \cite[Theorem~2.5(2)]{BailyLampert} bound the analytic rank of a form linearly by its Birch rank; Chen and Zhao \cite{ChenZhao} obtained lower bounds for the strength of the determinant. The relation between strength and analytic rank of trilinear forms was studied by Adiprasito, Kazhdan and Ziegler \cite{AKZ}.

\emph{Geometric rank} \cite[Definition~2.1]{KMZ}: $\GR(T)=a+b-\dim Z_{\Fb}$, where $Z\subseteq\A^a\times\A^b$ is the zero variety of $B$. It depends only on $T$ over $\Fb$, so it is invariant under extension of the field. Kopparty, Moshkovitz and Zuiddam proved that it does not depend on the choice of the two input slots \cite[Theorem~3.2]{KMZ}, that it is subadditive \cite[Lemma~4.4]{KMZ}, and that it lies between the subrank and the slice rank over $\Fb$ \cite[Theorem~4.1]{KMZ}. The slice rank over $\Fb$ can exceed the geometric rank; for the matrix multiplication tensor the inequality is strict \cite[Remark~6.6]{KMZ}.

\emph{$G$-stable rank} \cite{Derksen}: Derksen introduced a rank $\operatorname{rk}_G$ defined through geometric invariant theory, which does not change under extension of a perfect field \cite[Theorem~2.5]{Derksen} and satisfies $\frac2d\SR\le\operatorname{rk}_G\le\SR$ for tensors of order $d$ \cite[Corollary~3.7, Proposition~4.9]{Derksen}. We use it in Section~\ref{sec:slice} to bound how much the slice rank can drop under field extension.

\subsection{Analytic rank}
Let $E$ be a finite field and $\chi$ a nontrivial additive character of $E$. The bias of $t$ is
\[
\bias_E(t)=\mathbb E_{x,y,z}\,\chi\big(t(x,y,z)\big)=\Pr_{x,y}\big[B(x,y)=0\big],
\]
which is a positive number at most $1$ (Lemma~\ref{lem:bias}), and the analytic rank is $\AR_E(T)=-\log_{|E|}\bias_E(t)$. This notion was introduced by Gowers and Wolf \cite{GowersWolf} in their study of higher-degree uniformity, and it measures the failure of equidistribution of polynomials: Green and Tao \cite[Theorem~1.7]{GreenTao} proved that a polynomial of bounded degree that is far from equidistributed has bounded rank, which in the language of this section says that bounded analytic rank forces bounded partition rank. Lovett \cite{Lovett} proved that analytic rank is subadditive \cite[Theorem~1.5]{Lovett} and bounded by partition rank, $\AR_E\le\PR_E$ \cite[Theorem~1.7(i)]{Lovett}, using the identity
\[
\bias_E(t)=\Pr_{x_1,\dots,x_{d-1}}\big[t(x_1,\dots,x_{d-1},\cdot)\equiv0\big]
\]
\cite[eq.~(1)]{Lovett}, valid for tensors of any order $d$. Bhrushundi, Harsha, Hatami, Kopparty and Kumar \cite{BHHKK} related bias, correlation with lower-degree polynomials, and tensor rank for multilinear forms.

\subsection{Partition rank versus analytic rank}
The converse inequality, bounding partition rank by a function of analytic rank, is the central problem of the area. The successive bounds are:
\begin{itemize}
\item a bound depending on the field and of tower type, implicit in the work of Green and Tao \cite{GreenTao} and made effective in various forms, and the bounds of Kazhdan and Ziegler \cite{KazhdanZiegler} on properties of high rank varieties;
\item polynomial bounds, obtained independently by Janzer \cite[Theorem~1.10]{Janzer} and by Mili\'cevi\'c \cite[Theorem~3]{Milicevic};
\item linear bounds over large fields, by Cohen and Moshkovitz \cite[Theorem~1]{CohenMoshkovitzDuke}, and for bilinear maps (order three) over every finite field, $\SR\le3\GR\le8.13\,\AR$, by Cohen and Moshkovitz \cite[Theorem~1]{CohenMoshkovitzBilinear}, together with the comparison $\SR_F\le3\GR$ over perfect fields \cite[Theorem~3.1]{CohenMoshkovitzBilinear};
\item quasi-linear bounds for every order, by Moshkovitz and Zhu \cite[Theorem~2]{MoshkovitzZhuQuasi};
\item a linear bound for every order over every finite field, by Chen and Ye \cite[Theorem~1.1]{ChenYePR}.
\end{itemize}
Adiprasito, Kazhdan and Ziegler \cite[Theorem~1.13, Corollary~1.14]{AKZ} gave a linear bound for trilinear forms relating Schmidt rank and analytic rank.

\subsection{Field dependence}
Every rank in the list above, except the geometric rank and the $G$-stable rank, depends on the field. For slice and partition rank the dependence is monotone: a decomposition over $F$ remains one over every extension, so $\SR_{F'}(T)\le\SR_F(T)$ for $F\subseteq F'$. The first quantitative result in the opposite direction is due to Chen and Ye \cite{ChenYe}, who proved that partition rank and related ranks are stable under field extension up to a constant factor \cite[Proposition~5.4, Theorem~5.7]{ChenYe}; Moshkovitz and Zhu \cite{MoshkovitzZhuUniform} proved a uniform version. Chen and Ye also studied the geometry of multilinear varieties over infinite fields \cite{ChenYeInf}, and degenerate geometric rank has been studied in \cite{DPW}.

For analytic rank the dependence on the field is not monotone, and this is the subject of the present paper. Kopparty, Moshkovitz and Zuiddam proved that for a tensor over $\ZZ$ the analytic ranks of its reductions satisfy $\liminf_p\AR_{\FF_p}(T_p)=\GR(T)$ \cite[Theorem~8.1]{KMZ}. Chen and Ye stated a limit theorem along field extensions \cite[Theorem~4.3]{ChenYe}, whose proof applies the Lang--Weil estimate as if a top-dimensional component of the zero variety were defined over the base field. Tanaka \cite{Tanaka} observed that the limit need not exist, and constructed tensors of every order $d\ge4$ whose analytic rank oscillates along the extensions of a fixed finite field, leaving the case $d=3$ open \cite[Remark~1.4]{Tanaka}. Theorem~\ref{thm:dichotomy} describes exactly when and how the limit fails in every order, and Theorem~\ref{thm:Tk} settles the case $d=3$.

\subsection{Counting tools}
The asymptotic statements of this paper all rest on counting points of varieties over finite fields. The basic estimate is the Lang--Weil bound \cite{LangWeil}, in the explicit form of Cafure and Matera \cite{CafureMatera} (Theorem~\ref{thm:LW}); the elementary upper bound $\#V(\FF_Q)\le\deg V\cdot Q^{\dim V}$ (Proposition~\ref{prop:upper}) is due to Lachaud and Rolland \cite[Proposition~2.3]{LachaudRolland}, with degrees controlled by Heintz's B\'ezout inequality \cite{Heintz}. The sharper error terms that come from Deligne's proof of the Weil conjectures \cite{Deligne} are not needed. The periodicity in Theorem~\ref{thm:periodic} is a special case of the general fact, due to Chatzidakis, van den Dries and Macintyre \cite{CDM}, that the number of points of a definable set over $\FF_{q^m}$ is asymptotically $\mu q^{md}$ with $(\mu,d)$ depending on $m$ only through finitely many residue classes; we give a direct proof in the form needed, since we want to identify the exponents and the constants. For the integral examples of Section~\ref{sec:primes} we use the Chebotarev density theorem \cite{StevenhagenLenstra,SerreNXp,Neukirch}.

\subsection{Spaces of matrices of bounded rank}
A bilinear map $B$ is the same as a linear space of matrices $\{M(x)\}$, and the geometric rank is governed by the loci where $M(x)$ has small rank (Theorem~\ref{thm:strat}). Our small-format results use the classical theory of such spaces: the Kronecker classification of pencils \cite[Chapter~XII]{Gantmacher}, the bounds of Atkinson and Lloyd \cite{AtkinsonLloyd} and of Eisenbud and Harris \cite{EisenbudHarris} for spaces of matrices of bounded rank, and the relation between commutative and noncommutative rank \cite{FortinReutenauer,Lovasz,IQS}. The classification of $2\times2\times n$ tensors in Section~\ref{sec:types} is a finite-field version of this theory; for the relation between invariants and normal forms in such problems see \cite{GanzInvariants}, and for the complexity of related rank notions see \cite{GanzSubrank}.
\section{Preliminaries}\label{sec:prelim}

\subsection{Tensors, bilinear maps and zero sets}

A $3$-tensor over a field $F$ is a trilinear form $t\colon F^a\times F^b\times F^c\to F$, or equivalently a bilinear map $B\colon F^a\times F^b\to F^c$ with $t(x,y,z)=\langle B(x,y),z\rangle$. We write
\[
B(x,y)=M(x)\,y,
\]
where $M(x)$ is the $c\times b$ matrix whose entries are linear forms in $x$; its coefficients lie in $F$. We call $(a,b,c)$ the \emph{format} of $T$ and $a$, $b$, $c$ its \emph{sides}. For a field extension $E/F$ we write $T_E$ for the base change, which is given by the same coefficients.

\begin{definition}
For an extension $E/F$, the zero set of $T$ over $E$ is $Z(E)=\{(x,y)\in E^a\times E^b:\ B(x,y)=0\}$. The zero variety $Z\subseteq\A^{a+b}$ is the closed subscheme defined by the $c$ bilinear equations $B(x,y)=0$; we use only its underlying reduced variety. Over an algebraic closure $\bar F$ we write $Z_{\bar F}$.
\end{definition}

Since for fixed $x$ the fibre $\{y:\ M(x)y=0\}$ is a linear space of dimension $b-\operatorname{rank}M(x)$, for a finite field $E$ we have the basic formula
\begin{equation}\label{eq:countrank}
\#Z(E)=\sum_{x\in E^a}|E|^{\,b-\operatorname{rank}M(x)} .
\end{equation}
All our exact counts are evaluations of \eqref{eq:countrank}.

\subsection{Bias and analytic rank}

Let $E$ be a finite field and $\chi\colon E\to\CC^\times$ a nontrivial additive character. The \emph{bias} of $T$ over $E$ is
\[
\bias_E(T)=\mathbb E_{x\in E^a,\,y\in E^b,\,z\in E^c}\ \chi\big(t(x,y,z)\big),
\]
and the \emph{analytic rank} is $\AR_E(T)=-\log_{|E|}\bias_E(T)$ \cite{GowersWolf,Lovett}.

\begin{lemma}\label{lem:bias}
$\bias_E(T)=|E|^{-(a+b)}\#Z(E)$. In particular the bias is a positive rational number, it does not depend on $\chi$, and
\[
\AR_E(T)=(a+b)-\log_{|E|}\#Z(E).
\]
The value is the same for each of the three choices of two input slots: $|E|^{-(a+b)}\#Z_{xy}(E)=|E|^{-(a+c)}\#Z_{xz}(E)=|E|^{-(b+c)}\#Z_{yz}(E)$, where $Z_{xz}=\{(x,z): t(x,\cdot,z)=0\}$ and so on.
\end{lemma}

\begin{proof}
For fixed $(x,y)$, $z\mapsto\chi(\langle B(x,y),z\rangle)$ is a character of $E^c$; it is trivial if $B(x,y)=0$ and nontrivial otherwise, because a nonzero linear functional on $E^c$ is surjective onto $E$ and $\chi$ is nontrivial. Averaging over $z$ gives $1$ in the first case and $0$ in the second. Averaging over $(x,y)$ gives the first formula. The bias is visibly symmetric in the three slots, so averaging first over $y$ or over $x$ gives the other two expressions.
\end{proof}

This identity is \cite[equation~(1)]{Lovett}; Adiprasito, Kazhdan and Ziegler note the independence of the character \cite[Corollary~1.6]{AKZ}. We shall freely choose whichever two slots are convenient as inputs.

\begin{lemma}\label{lem:ARbasic}
Let $T$ be of format $(a,b,c)$ over $\Fq$ and $E$ a finite extension.
\begin{enumerate}
\item $0\le\AR_E(T)\le\min(a,b,c)$, and $\AR_E(T)=0$ if and only if $T=0$.
\item $\AR_E(T\oplus T')=\AR_E(T)+\AR_E(T')$ for the direct sum of two tensors.
\item If $T$ is obtained from $T'$ by invertible linear changes of coordinates in the three slots, then $\AR_E(T)=\AR_E(T')$. Adding zero coordinates to a slot does not change $\AR$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\#Z(E)\le|E|^{a+b}$ gives $\AR\ge0$, with equality iff $B$ vanishes identically on $E^a\times E^b$, which for a bilinear map means $B=0$. The pairs $(0,y)$ give $\#Z(E)\ge|E|^b$, hence $\AR\le a$; likewise $\AR\le b$, and $\AR\le c$ follows from slot symmetry (Lemma~\ref{lem:bias}). (2) The zero set of $T\oplus T'$ is the product of the two zero sets. (3) The count \eqref{eq:countrank} is invariant under the changes of coordinates, and a zero coordinate in the $x$-slot multiplies $\#Z(E)$ and $|E|^{a+b}$ by $|E|$.
\end{proof}

We say that the analytic rank of $T$ \emph{converges} if $\AR_{\Fqm}(T)$ has a limit as $m\to\infty$.

\subsection{Geometric rank}

\begin{definition}[{\cite[Definition~2.1]{KMZ}}]
The geometric rank of $T$ is $\GR(T)=(a+b)-\dim Z_{\bar F}$.
\end{definition}

By \cite[Theorem~3.2]{KMZ} the codimensions of the three zero varieties $Z_{xy},Z_{xz},Z_{yz}$ coincide, so $\GR$ does not depend on the choice of input slots. Since $\{0\}\times\A^b\subseteq Z$, $\GR(T)\le a$, and by symmetry $\GR(T)\le\min(a,b,c)$. Since the zero variety of $T\oplus T'$ is the product, $\GR$ is additive on direct sums. The geometric rank does not change under extension of the base field, since it is defined over $\bar F$; in particular $\GR(T)=\GR(T_{\Fqm})$.

The variety $Z$ is stable under the action $(s,t)\cdot(x,y)=(sx,ty)$ of the torus $\mathbb G_m^2$. A connected algebraic group permutes the finitely many irreducible components of a variety it acts on, and the induced action on a finite set is trivial; so every irreducible component of $Z_{\bar F}$ is stable under the torus, and taking $s,t\to0$ shows that it contains the origin.

\begin{definition}
A \emph{top component} of $T$ is an irreducible component of $Z_{\Fb}$ of dimension $\dim Z_{\Fb}=a+b-\GR(T)$.
\end{definition}

The notion depends on the choice of input slots; whenever we speak of top components we fix the slots $(x,y)$ unless we say otherwise. Corollary~\ref{cor:slotindep} below shows that the \emph{existence} of a top component defined over $\Fq$ does not depend on that choice.

\subsection{Frobenius and fields of definition}

Let $\Frob\colon\Fb^n\to\Fb^n$ be the coordinatewise $q$-power map. A closed subvariety $V\subseteq\A^n_{\Fb}$ is \emph{defined over} $\Fqm$ if its ideal is generated by polynomials with coefficients in $\Fqm$.

\begin{lemma}\label{lem:descent}
Let $V\subseteq\A^n_{\Fb}$ be closed. Then $\Frob(V)$ is closed, and $V$ is defined over $\Fqm$ if and only if $\Frob^m(V)=V$. If $V$ is defined over $\Fqm$ then $V(\Fqm)=\{P\in V:\ \Frob^m(P)=P\}$. If $V$ is defined over $\Fq$, then $\Frob$ permutes the irreducible components of $V$, preserving their dimensions.
\end{lemma}

\begin{proof}
For a polynomial $f$ let $f^{(m)}$ be the polynomial obtained by raising its coefficients to the power $q^m$. Then $f^{(m)}(\Frob^m(P))=f(P)^{q^m}$, so $\Frob^m(V)$ is the zero set of the ideal $I^{(m)}=\{f^{(m)}:f\in I(V)\}$, which is radical because $f\mapsto f^{(m)}$ is a ring automorphism of $\Fb[x]$. If $V$ is defined over $\Fqm$, its generators satisfy $f^{(m)}=f$, so $\Frob^m(V)=V$. Conversely, suppose $\Frob^m(V)=V$, so that $I=I(V)$ satisfies $I^{(m)}=I$. Choose finitely many generators of $I$; their coefficients lie in a finite field $\FF_{q^{mr}}$. For each $d$ the space $I_{\le d}$ of elements of $I$ of degree $\le d$ is spanned by elements with coefficients in $\FF_{q^{mr}}$ once $d$ exceeds the degrees of the generators; so $I_{\le d}=W\otimes\Fb$ for the $\FF_{q^{mr}}$-subspace $W=I_{\le d}\cap\FF_{q^{mr}}[x]_{\le d}$, which is stable under the semilinear action of $\Gal(\FF_{q^{mr}}/\Fqm)$ by $f\mapsto f^{(m)}$. By Galois descent for vector spaces (Speiser's lemma; \cite[Ch.~X, \S1, Proposition~3 and \S2]{SerreLocal}), $W$ is spanned by its $\Gal$-invariant elements, which have coefficients in $\Fqm$. Hence $I$ is generated by polynomials over $\Fqm$. The description of $V(\Fqm)$ is immediate: a point with coordinates in $\Fqm$ is fixed by $\Frob^m$, and conversely. Finally, if $V=\Frob(V)$ then $\Frob$, being a homeomorphism of $V$ (its inverse on points is the inverse Frobenius), permutes the irreducible components, and preserves dimension because it is a bijective morphism with finite fibres onto its image and the same holds for its inverse on points.
\end{proof}

For a $3$-tensor over $\Fq$, the zero variety $Z_{\Fb}$ is defined over $\Fq$, and $\Frob$ permutes the top components. We call a top component \emph{rational} if it is $\Frob$-stable, that is, defined over $\Fq$.

\subsection{Counting points}

We use two estimates. The first is the Lang--Weil theorem \cite{LangWeil}, in the explicit form of Cafure and Matera.

\begin{theorem}[Lang--Weil; {\cite[Theorem~7.1]{CafureMatera}}]\label{thm:LW}
Let $V\subseteq\A^n$ be a geometrically irreducible variety of dimension $r>0$ and degree $\delta$ defined over $\FF_Q$. If $Q>2(r+1)\delta^2$, then
\[
\big|\#V(\FF_Q)-Q^r\big|<(\delta-1)(\delta-2)Q^{r-1/2}+5\delta^{13/3}Q^{r-1}.
\]
\end{theorem}

The error term $Q^{r-1/2}$ is the one predicted by the Weil conjectures, proved by Deligne \cite{Deligne}; we only need that it is $o(Q^r)$. The second is the elementary upper bound; see \cite[Proposition~2.3]{LachaudRolland} and \cite[Lemma~2.1]{CafureMatera}.

\begin{proposition}\label{prop:upper}
If $V\subseteq\A^n$ is a variety of dimension $r$ and degree $\delta$ (the sum of the degrees of its irreducible components), defined over $\FF_Q$ or not, then $\#\big(V\cap\FF_Q^n\big)\le\delta Q^r$.
\end{proposition}

All varieties to which we apply these results are obtained from $Z_{\Fb}$ by finitely many operations (components, intersections, unions) that do not depend on $m$; so their degrees are bounded independently of $m$ (by the B\'ezout inequality of Heintz \cite[Theorem~1]{Heintz}, $\deg(V\cap W)\le\deg V\cdot\deg W$, and $\deg Z\le 2^c$). The implied constants below depend on $T$ but not on $m$.

\begin{remark}\label{rem:LWlocal}
Theorem~\ref{thm:LW} extends to a locally closed set $P=\bar P\setminus W$ with $\bar P$ geometrically irreducible of dimension $r$, defined over $\FF_Q$, and $W\subsetneq\bar P$ closed and defined over $\FF_Q$: by Proposition~\ref{prop:upper} applied to $W$, $\#P(\FF_Q)=Q^r+O(Q^{r-1/2})$, the constant depending on the degrees of $\bar P$ and $W$. The case $r=0$ is trivial: $P$ is then a single point.
\end{remark}

\subsection{Tensor products of finite fields}

The following lemma is the algebraic engine of the paper; it is a standard fact about finite fields (compare \cite[Chapter~2]{LidlNiederreiter}), which we prove in the form we need. Let $k,m\ge1$, $g=\gcd(k,m)$ and $\ell=\mathrm{lcm}(k,m)$. Inside $\Fb$ put $K=\FF_{q^k}$, $E=\Fqm$ and $L=\FF_{q^\ell}=KE$. Let $\sigma\in\Gal(K/\Fq)$ be the $q$-power map.

\begin{lemma}\label{lem:tensorfields}
The map
\[
\Psi\colon K\otimes_{\Fq}E\longrightarrow L^{g},\qquad a\otimes b\longmapsto\big(\sigma^{j}(a)\,b\big)_{j=0}^{g-1},
\]
is an isomorphism of $E$-algebras. Let $t\ge0$ be an integer with $mt\equiv g\pmod k$ and let $\rho=\Frob^{mt}|_L\in\Gal(L/E)$. Then $\Psi\circ(\sigma\otimes\mathrm{id}_E)\circ\Psi^{-1}$ is the map
\[
\tau\colon(w_0,\dots,w_{g-1})\longmapsto(w_1,w_2,\dots,w_{g-1},\rho(w_0)).
\]
In particular $\tau$ is a ring automorphism of $L^g$ which permutes the factors cyclically and is bijective on each factor. If $k\mid m$ then $g=k$, $L=E$, $\rho=\mathrm{id}$ and $\tau$ is the cyclic shift of $E^k$. If $\gcd(k,m)=1$ then $K\otimes E\cong L$ is a field.
\end{lemma}

\begin{proof}
Let $\alpha$ be a generator of $K$ over $\Fq$ with minimal polynomial $f$ of degree $k$; its roots are $\sigma^j(\alpha)$, $j\in\ZZ/k$. Then $K\otimes E\cong E[X]/(f)$. Over $E$, the Galois group $\Gal(\Fb/E)$ is generated by $\Frob^m$, which acts on the roots by $\sigma^j(\alpha)\mapsto\sigma^{j+m}(\alpha)$. The orbits of $j\mapsto j+m$ on $\ZZ/k$ are the cosets of the subgroup $m\ZZ/k\ZZ=g\ZZ/k\ZZ$, so there are exactly $g$ of them, with representatives $j=0,\dots,g-1$, each of size $k/g$. Hence $f=f_0f_1\cdots f_{g-1}$ over $E$ with $f_j$ irreducible with root $\sigma^j(\alpha)$, and by the Chinese remainder theorem
\[
E[X]/(f)\cong\prod_{j=0}^{g-1}E[X]/(f_j)\cong\prod_{j=0}^{g-1}E(\sigma^j(\alpha))=L^g,\qquad X\mapsto(\sigma^j(\alpha))_j ,
\]
where $E(\sigma^j(\alpha))=EK=L$. On elements $a=h(\alpha)$, $h\in\Fq[X]$, this is $a\otimes b\mapsto(h(\sigma^j\alpha)b)_j=(\sigma^j(a)b)_j$, which is $\Psi$.

For $a\in K$ and $b\in E$, $\Psi((\sigma\otimes\mathrm{id})(a\otimes b))=(\sigma^{j+1}(a)b)_{j=0}^{g-1}$. For $j<g-1$ the $j$-th entry is the $(j+1)$-st entry of $\Psi(a\otimes b)$. For $j=g-1$ it is $\sigma^g(a)b$. Since $mt\equiv g\pmod k$, $\sigma^g=\sigma^{mt}=\Frob^{mt}|_K$, and $\rho=\Frob^{mt}$ fixes $E$ pointwise; so $\sigma^g(a)b=\rho(a)\rho(b)=\rho(ab)$, the image under $\rho$ of the $0$-th entry. Both sides are additive, so the formula holds on all of $K\otimes E$. If $k\mid m$ then $g=k$ and we may take $t=0$, so $\rho=\mathrm{id}$, and $L=E$. If $g=1$ the product has one factor.
\end{proof}

We shall also use the version over $\Fb$, which is the case $k\mid m$ followed by extension of scalars.

\begin{lemma}\label{lem:splitFbar}
The map $\Psi\colon K\otimes\Fb\to\Fb^{k}$, $a\otimes b\mapsto(\sigma^j(a)b)_{j\in\ZZ/k}$, is an isomorphism of $\Fb$-algebras. Under it, $\sigma\otimes\mathrm{id}$ becomes the shift $(w_j)_j\mapsto(w_{j+1})_j$, and the $q$-Frobenius $\mathrm{id}\otimes\Frob$ (the Frobenius of the $\Fq$-structure $K\otimes\Fq\subset K\otimes\Fb$) becomes $(w_j)_j\mapsto(w_{j-1}^{\,q})_j$.
\end{lemma}

\begin{proof}
The first two statements follow from Lemma~\ref{lem:tensorfields} with $m=k$ by extending scalars from $\FF_{q^k}$ to $\Fb$. For the last, $\Psi(a\otimes b^q)_j=\sigma^j(a)b^q=(\sigma^{j-1}(a)b)^q$ because $\sigma^{j}(a)=\sigma^{j-1}(a)^q$.
\end{proof}

We call the coordinates $w_j$ the \emph{split coordinates} and the index $j\in\ZZ/k$ a \emph{site}. Lemma~\ref{lem:splitFbar} says that Frobenius moves every split coordinate one site forward (and raises it to the $q$-th power). This is the whole source of the phenomena in this paper.
\section{The stratification of the zero set}\label{sec:strat}

Fix a $3$-tensor $T$ over $\Fq$ with input slots $(x,y)$, and work over $\Fb$. For an irreducible closed subvariety $Y\subseteq\A^a$ let
\[
r(Y)=\max_{x\in Y}\operatorname{rank}M(x)
\]
be the generic rank of $M$ on $Y$, and $Y^\circ=\{x\in Y:\ \operatorname{rank}M(x)=r(Y)\}$, a dense open subset of $Y$ (the complement of the vanishing locus of the $r(Y)$-minors). Put
\[
K(Y)=\overline{\{(x,y):\ x\in Y^\circ,\ M(x)y=0\}}\subseteq Z,\qquad \nu(Y)=\codim_{\A^a}Y+r(Y).
\]
We call $\nu(Y)$ the \emph{value} of $Y$ and $K(Y)$ the \emph{kernel bundle} over $Y$.

\begin{theorem}\label{thm:strat}
\begin{enumerate}
\item $K(Y)$ is irreducible of dimension $\dim Y+b-r(Y)=a+b-\nu(Y)$, and $Y=\overline{\mathrm{pr}_x(K(Y))}$.
\item $\GR(T)=\min_Y\nu(Y)$, the minimum over all irreducible closed $Y\subseteq\A^a$.
\item The top components of $T$ are exactly the $K(Y)$ with $\nu(Y)=\GR(T)$, and $Y\mapsto K(Y)$ is a bijection from the set of minimisers onto the set of top components.
\item $\Frob(K(Y))=K(\Frob(Y))$ and $\nu(\Frob(Y))=\nu(Y)$. In particular $K(Y)$ is rational if and only if $Y$ is defined over $\Fq$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Over $Y^\circ$ the set $\{(x,y):M(x)y=0\}$ is the kernel of a morphism of vector bundles of constant rank $r(Y)$, hence a vector bundle of rank $b-r(Y)$ over the irreducible variety $Y^\circ$. It is therefore irreducible of dimension $\dim Y+b-r(Y)$, and so is its closure. Its projection to $\A^a$ is $Y^\circ$ (the fibres contain $0$), whose closure is $Y$.

(2) For each $r$ let $X_r=\{x\in\A^a:\operatorname{rank}M(x)=r\}$, a locally closed set. Let $Y_{r,1},\dots,Y_{r,n_r}$ be the irreducible components of $\overline{X_r}$ that meet $X_r$ in a nonempty set. Since $X_r$ is open in $\overline{X_r}$, the set $X_r\cap Y_{r,j}$ is open in $Y_{r,j}$; it is dense when nonempty, and on it the rank is $r$, which is the maximum of the rank on $\overline{X_r}$ (rank is lower semicontinuous, so $\operatorname{rank}\le r$ on $\overline{X_r}$). Hence $r(Y_{r,j})=r$ and $X_r\cap Y_{r,j}\subseteq Y_{r,j}^\circ$, and
\[
Z=\bigcup_r\ \{(x,y):x\in X_r,\ M(x)y=0\}\subseteq\bigcup_{r,j}K(Y_{r,j}) .
\]
Each $K(Y)$ lies in $Z$ because $Z$ is closed. So $Z$ is the finite union of the irreducible closed sets $K(Y_{r,j})$, and $\dim Z=\max_{r,j}(a+b-\nu(Y_{r,j}))$. For an arbitrary irreducible $Y$, $K(Y)\subseteq Z$ gives $a+b-\nu(Y)\le\dim Z$. Together: $\dim Z=a+b-\min_Y\nu(Y)$, which is (2).

(3) If $\nu(Y)=\GR(T)$, then $K(Y)$ is an irreducible closed subset of $Z$ of dimension $\dim Z$, hence a top component. Conversely, every irreducible component of $Z$ is one of the $K(Y_{r,j})$ (an irreducible set contained in a finite union of closed sets lies in one of them, and components are maximal), and a top one has $\nu(Y_{r,j})=\GR(T)$. Injectivity follows from $Y=\overline{\mathrm{pr}_x K(Y)}$.

(4) Since $M$ has coefficients in $\Fq$, $M(\Frob(x))=\Frob(M(x))$ entrywise, so $\operatorname{rank}M(\Frob x)=\operatorname{rank}M(x)$, $\Frob(Y^\circ)=\Frob(Y)^\circ$, and $\Frob$ maps the kernel of $M(x)$ onto the kernel of $M(\Frob x)$. As $\Frob$ is a homeomorphism preserving dimension (Lemma~\ref{lem:descent}), the claims follow; the last one uses (3) and Lemma~\ref{lem:descent}.
\end{proof}

The theorem is a version of the familiar description of $\GR$ through the rank stratification of the slices; the codimension formula is implicit in \cite{KMZ}, and the min formula over subvarieties is the geometric analogue of the formula $\AR\approx\min(\text{codim}+\text{rank})$ one obtains from \eqref{eq:countrank}.

\begin{corollary}\label{cor:easybounds}
$\GR(T)\le\nu(\A^a)=R$, the generic rank of $M$ on $\A^a$, and $\GR(T)\le\nu(\{0\})=a$. If $\GR(T)=R$ then $K(\A^a)$ is a rational top component; if $\GR(T)=a$ then $\{0\}\times\A^b$ is a rational top component. More generally, if $\GR(T)=\nu(Y)$ for some $Y$ defined over $\Fq$, then $T$ has a rational top component.
\end{corollary}

\begin{proof}
Immediate from Theorem~\ref{thm:strat}(2)--(4), since $\A^a$ and $\{0\}$ are defined over $\Fq$ and $K(\{0\})=\{0\}\times\A^b$.
\end{proof}

\begin{example}\label{ex:matrix}
If $M(x)$ has rank at most $1$ for every $x$ (for instance if $c=1$, so that $T$ is a pencil of linear forms), then either $T=0$ and $\GR=0$, or $\GR(T)\ge1$ (a nonzero bilinear map does not vanish on a dense open subset of $\A^{a+b}$) and $\GR(T)\le\nu(\A^a)=1$. In both cases $\A^a$ is a minimiser and $K(\A^a)$ is a rational top component.
\end{example}

\begin{example}\label{ex:fieldmult}
Let $K=\FF_{q^2}$ and let $T$ be the multiplication map $K\times K\to K$, a $2\times2\times2$ tensor over $\Fq$. In the split coordinates of Lemma~\ref{lem:splitFbar} it becomes $(x_1y_1,x_2y_2)$. The strata are $\A^2$ (value $2$), the lines $\{x_1=0\}$, $\{x_2=0\}$ (value $1+1=2$) and $\{0\}$ (value $2$). So $\GR=2$, the four top components are $\{x=0\}$, $\{x_1=0,y_2=0\}$, $\{x_2=0,y_1=0\}$, $K(\A^2)=\{y=0\}$; Frobenius swaps the middle two and fixes the others. The analytic rank converges, as it must since one side is $2$ (Theorem~\ref{thm:sides}): $\#Z(\Fqm)$ equals $2e^2-1$ for $m$ odd and $(2e-1)^2$ for $m$ even ($e=q^m$), so $\AR=4-\log_e(2e^2-1)$ or $4-2\log_e(2e-1)$, both tending to $2$. The parity of $m$ is visible in the second-order term only.
\end{example}

The counts in Example~\ref{ex:fieldmult} are the ones of type~A in Theorem~\ref{thm:types}: the span of the slices is a copy of $\FF_{q^2}$ inside $M_2(\Fq)$.
\section{Asymptotic periodicity and the convergence dichotomy}\label{sec:period}

\subsection{A Frobenius-stable partition}

\begin{lemma}\label{lem:pieces}
Let $V\subseteq\A^n_{\Fb}$ be a closed subvariety defined over $\Fq$. There is a finite partition $V=P_1\sqcup\dots\sqcup P_s$ into nonempty locally closed subsets with the following properties.
\begin{enumerate}
\item Each $\overline{P_i}$ is irreducible, $\dim P_i=\dim\overline{P_i}$, and $\overline{P_i}\setminus P_i$ is closed.
\item $\Frob$ permutes the $P_i$.
\item The pieces of dimension $\dim V$ are exactly the sets $C^\circ=C\setminus\bigcup_{C'\ne C}C'$, where $C$ runs over the irreducible components of $V$ of maximal dimension and $C'$ over all other irreducible components of $V$.
\item If $\Frob^m(P_i)=P_i$, then $\overline{P_i}$ and $\overline{P_i}\setminus P_i$ are defined over $\Fqm$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $V_0=V$. Given a closed $\Frob$-stable $V_t$ with irreducible components $C_1,\dots,C_s$, let $C_j^\circ=C_j\setminus\bigcup_{l\ne j}C_l$; these are nonempty (components are not contained in the union of the others), open and dense in $C_j$, and pairwise disjoint. Let $V_{t+1}=\bigcup_{j<l}(C_j\cap C_l)=V_t\setminus\bigcup_jC_j^\circ$. It is closed, and it is $\Frob$-stable because $\Frob$ permutes the $C_j$ (Lemma~\ref{lem:descent}); for the same reason $\Frob$ permutes the sets $C_j^\circ$. Since $C_j\cap C_l$ is a proper closed subset of the irreducible $C_j$, $\dim V_{t+1}<\dim V_t$. So the process stops, and the sets $C_j^\circ$ produced at all stages form the required partition. Property (1) holds because $\overline{C_j^\circ}=C_j$ and $C_j\setminus C_j^\circ=C_j\cap\bigcup_{l\ne j}C_l$. Property (3) holds because all pieces produced after the first stage have dimension $<\dim V_1\le\dim V-1$ when $V_1$ is nonempty, and at the first stage $\dim C_j^\circ=\dim C_j$. For (4): if $\Frob^m$ fixes $P=C_j^\circ$, it fixes $C_j=\overline P$ and permutes the other components of $V_t$, hence fixes their union and $\overline P\setminus P$; now apply Lemma~\ref{lem:descent}.
\end{proof}

\subsection{The periodicity theorem}

Let $T$ be a $3$-tensor over $\Fq$ of format $(a,b,c)$, with zero variety $Z=Z_{\Fb}$ of dimension $D=a+b-\GR(T)$. Apply Lemma~\ref{lem:pieces} to $Z$. For a piece $P$ let $\ell(P)\ge1$ be the length of its $\Frob$-orbit, so that $\Frob^m(P)=P$ if and only if $\ell(P)\mid m$. Let $N=\mathrm{lcm}_P\,\ell(P)$ and for $m\ge1$ define
\begin{align*}
D(m)&=\max\{\dim P:\ \ell(P)\mid m\},\\
\kappa(m)&=\#\{P:\ \ell(P)\mid m,\ \dim P=D(m)\},\\
\delta(m)&=D-D(m).
\end{align*}
The set over which the maximum is taken is nonempty: the piece containing the origin is mapped by $\Frob$ to the piece containing $\Frob(0)=0$, so it has $\ell=1$.

\begin{theorem}\label{thm:periodic}
With this notation,
\begin{align*}
\#Z(\Fqm)&=\kappa(m)\,q^{mD(m)}\big(1+O(q^{-m/2})\big),\\
\AR_{\Fqm}(T)&=\GR(T)+\delta(m)-\frac{\log\kappa(m)}{m\log q}+O\big(q^{-m/2}\big).
\end{align*}
The functions $D,\kappa,\delta$ depend only on $\gcd(m,N)$. If $m\mid m'$ then $\delta(m')\le\delta(m)$. Finally $\delta(m)=0$ if and only if $\Frob^m$ fixes some top component of $T$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:descent}, $Z(\Fqm)$ is the set of $\Frob^m$-fixed points of $Z$, which is the disjoint union over the pieces $P$ of the $\Frob^m$-fixed points of $P$. If $\ell(P)\nmid m$ then $\Frob^m(P)$ is a piece different from $P$, hence disjoint from it, and $P$ contains no fixed point. If $\ell(P)\mid m$, then $\overline P$ and $\overline P\setminus P$ are defined over $\Fqm$ (Lemma~\ref{lem:pieces}(4)), $\overline P$ is geometrically irreducible, and the fixed points of $\Frob^m$ in $P$ are the $\Fqm$-points of $P$. By Remark~\ref{rem:LWlocal}, $\#P(\Fqm)=q^{m\dim P}+O(q^{m(\dim P-1/2)})$, where the constant depends only on the degrees of $\overline P$ and $\overline P\setminus P$; these do not depend on $m$, and there are finitely many pieces. Summing over the pieces with $\ell(P)\mid m$ gives the first formula, and Lemma~\ref{lem:bias} gives the second, since $\log_{q^m}(1+O(q^{-m/2}))=O(q^{-m/2})$.

The condition $\ell(P)\mid m$ is equivalent to $\ell(P)\mid\gcd(m,N)$, so $D$, $\kappa$ and $\delta$ depend only on $\gcd(m,N)$. If $m\mid m'$ then every piece counted for $m$ is counted for $m'$, so $D(m')\ge D(m)$. Finally, $D(m)=D$ if and only if some piece of dimension $D$ is fixed by $\Frob^m$; by Lemma~\ref{lem:pieces}(3) these pieces are the sets $C^\circ$ for the top components $C$, and $\Frob^m(C^\circ)=C^\circ$ if and only if $\Frob^m(C)=C$.
\end{proof}

\begin{theorem}[Convergence dichotomy]\label{thm:dichotomy}
Let $T$ be a $3$-tensor over $\Fq$.
\begin{enumerate}
\item If some top component of $T$ is defined over $\Fq$, then $\AR_{\Fqm}(T)=\GR(T)-\frac{\log\kappa(m)}{m\log q}+O(q^{-m/2})$ for every $m$, where $1\le\kappa(m)\le$ the number of top components; hence $\AR_{\Fqm}(T)\to\GR(T)$.
\item If no top component is defined over $\Fq$, then $\AR_{\Fqm}(T)\ge\GR(T)+1-O(1/m)$ for every $m$ with $\gcd(m,N)=1$, in particular for every prime $m>N$, while $\AR_{\Fqm}(T)\to\GR(T)$ along $m\in N\ZZ$. So $(\AR_{\Fqm}(T))_m$ has no limit, its $\liminf$ is $\GR(T)$ and its $\limsup$ is at least $\GR(T)+1$.
\item In all cases the set of limit points of $(\AR_{\Fqm}(T))_m$ is $\{\GR(T)+\delta(r):\ r\in\ZZ/N\}$, a finite set of integers contained in $[\GR(T),\min(a,b,c)]$ and containing $\GR(T)$, and $\AR_{\FF_{q^{m_j}}}(T)\to\GR(T)$ for every sequence $m_j\to\infty$ such that $N\mid m_j$ for all large $j$; for example $m_j=j!$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If a top component is $\Frob$-stable, it is $\Frob^m$-stable for every $m$, so $\delta\equiv0$ and Theorem~\ref{thm:periodic} applies with $D(m)=D$ and $\kappa(m)\ge1$ bounded. (2) If no top component is $\Frob$-stable, then $\delta(1)\ge1$, and $\delta(m)=\delta(\gcd(m,N))=\delta(1)$ when $\gcd(m,N)=1$; the term $\log\kappa(m)/(m\log q)$ is $O(1/m)$. Along $m\in N\ZZ$ every piece is fixed, so $\delta(m)=\delta(N)=0$. (3) Along each residue class $m\equiv r\pmod N$ the sequence converges to $\GR(T)+\delta(r)$ by Theorem~\ref{thm:periodic}; since there are finitely many classes, these are all the limit points. They are integers, $\delta(0)=\delta(N)=0$, and they are at most $\min(a,b,c)$ by Lemma~\ref{lem:ARbasic}(1).
\end{proof}

Part~(2) contains the statement $\liminf_m\AR_{\Fqm}(T)=\GR(T)$ recorded by Tanaka \cite[Remark~1.4]{Tanaka} as the analogue of \cite[Theorem~8.1]{KMZ}; it is also what the argument of \cite[Theorem~4.3]{ChenYe} proves once the Lang--Weil lower bound is applied only along extensions over which a top component is defined. Part~(3) shows that the limit theorem holds along the divisibility-directed system of finite extensions of $\Fq$, which is the point left open in \cite[Remark~1.4]{Tanaka}. The upper bound $\AR_{\Fqm}(T)\le\GR(T)+O(1/m)$ along $m\in N\ZZ$ and the lower bound $\AR_{\Fqm}(T)\ge\GR(T)-O(1/m)$ for all $m$ (from Proposition~\ref{prop:upper} and the degree bound $\deg Z\le 2^c$) are the two halves of \cite[Theorem~4.3]{ChenYe} that survive.

\begin{remark}\label{rem:quant}
The lower bound $\AR_{\Fqm}(T)\ge\GR(T)-\log_{q^m}\deg Z$ holds for \emph{every} $m$, by Proposition~\ref{prop:upper}. In particular, with $\deg Z\le 2^c$, $\AR_{\Fqm}(T)\ge\GR(T)-c/(m\log_2q)$.
\end{remark}

The jump by one in Theorem~\ref{thm:dichotomy}(2) can also be made explicit, without Lang--Weil.

\begin{proposition}\label{prop:explicitjump}
Let $T$ be a $3$-tensor over $\Fq$ with $c$ output coordinates, and let $m\ge1$ be such that $\Frob^m$ fixes no top component of $T$. Then
\[
\#Z(\Fqm)\le4^c\,q^{m(a+b-\GR(T)-1)},\qquad\text{so}\qquad\AR_{\Fqm}(T)\ge\GR(T)+1-\frac{2c}{m\log_2q}.
\]
\end{proposition}

\begin{proof}
Let $C_1,\dots,C_t$ be the top components and $C'_1,\dots,C'_s$ the other irreducible components of $Z$, and let $D=a+b-\GR(T)$. A point $P\in Z(\Fqm)$ lying on some $C_i$ is fixed by $\Frob^m$, so it lies on $C_i\cap\Frob^m(C_i)$, and $\Frob^m(C_i)=C_j$ with $j\ne i$. Hence
\[
Z(\Fqm)\subseteq Z':=\bigcup_{i<j}(C_i\cap C_j)\ \cup\ \bigcup_lC'_l ,
\]
an algebraic set of dimension at most $D-1$. By the B\'ezout inequality \cite[Theorem~1]{Heintz}, $\deg(C_i\cap C_j)\le\deg C_i\deg C_j$, so the sum of the degrees of the irreducible components of $Z'$ is at most $\sum_{i<j}\deg C_i\deg C_j+\sum_l\deg C'_l\le(\deg Z)^2\le4^c$, where $\deg Z=\sum_i\deg C_i+\sum_l\deg C'_l\le2^c$ because $Z$ is cut out by $c$ quadrics. By Proposition~\ref{prop:upper}, an algebraic set of dimension $\le D-1$ whose components have total degree $\le4^c$ has at most $4^cq^{m(D-1)}$ points over $\Fqm$.
\end{proof}

For $T_2$ the proposition gives $\AR_{\Fqm}(T_2)\ge4-8/m$ for odd $m$ and $q=2$, against the exact value $4-\log_{2^m}(3-2^{1-2m})$.

\begin{example}[Several limit values]\label{ex:T2T3}
By Corollary~\ref{cor:directsum} below and Theorem~\ref{thm:Tk}, the direct sum $T_2\oplus T_3$, a $10\times10\times10$ tensor with $\GR=3+5=8$, has $\delta(m)=[2\nmid m]+[3\nmid m]$, so its analytic rank has the three limit points $8$ ($6\mid m$), $9$ ($m$ divisible by exactly one of $2,3$) and $10$ ($\gcd(m,6)=1$).
\end{example}

\subsection{Consequences}

\begin{corollary}\label{cor:slotindep}
Whether $T$ has a top component defined over $\Fq$ does not depend on the choice of the two input slots. More generally, the functions $\delta$ computed from the three zero varieties $Z_{xy}$, $Z_{xz}$, $Z_{yz}$ coincide.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:bias} the sequence $\AR_{\Fqm}(T)$ does not depend on the choice of slots, and by Theorem~\ref{thm:periodic} it determines $\GR(T)+\delta(m)=\lim_{j\to\infty}\AR_{\FF_{q^{m(1+jN)}}}(T)$, where we use $\gcd(m(1+jN),N)=\gcd(m,N)$ for any common multiple $N$ of the periods of the three varieties. Now apply Theorem~\ref{thm:dichotomy}(1)--(2).
\end{proof}

\begin{corollary}\label{cor:directsum}
For tensors $T,T'$ over $\Fq$, $\delta_{T\oplus T'}=\delta_T+\delta_{T'}$, with all functions viewed on $\ZZ/\mathrm{lcm}(N_T,N_{T'})$. In particular $T\oplus T'$ converges if and only if both $T$ and $T'$ converge.
\end{corollary}

\begin{proof}
$\AR$ and $\GR$ are additive on direct sums (Lemma~\ref{lem:ARbasic}(2) and Section~\ref{sec:prelim}); take limits along residue classes. Since $\delta\ge0$, the sum vanishes identically iff both summands do.
\end{proof}

\begin{corollary}\label{cor:amplitude}
For every $3$-tensor $T$ over $\Fq$, $0\le\limsup_m\AR_{\Fqm}(T)-\liminf_m\AR_{\Fqm}(T)\le\min(a,b,c)-\GR(T)$, and the difference is an integer. If $T$ does not converge, the difference is at least $1$.
\end{corollary}

\begin{remark}\label{rem:CDM}
The shape of Theorem~\ref{thm:periodic}, a count $\kappa\,q^{mD}$ with $(\kappa,D)$ periodic in $m$, is an instance of the theorem of Chatzidakis, van den Dries and Macintyre on definable sets over finite fields \cite[Main Theorem]{CDM}, which shows that for every first-order formula the number of solutions over $\FF_Q$ is $\mu Q^d+O(Q^{d-1/2})$ with $(d,\mu)$ from a finite set. What we need here is the explicit identification of $D(m)$ with the dimension of the largest $\Frob^m$-stable piece, and of $\delta(m)=0$ with the $\Frob^m$-stability of a top component.
\end{remark}

\begin{remark}\label{rem:CYgap}
In the proof of \cite[Theorem~4.3]{ChenYe} the Lang--Weil lower bound is applied to an $\FF_q$-irreducible component $X$ of the projectivised zero set of top dimension; when $X$ is not geometrically irreducible, $X(\Fqm)$ is contained in the intersection of conjugate geometric components for every $m$ not divisible by the length of the Frobenius orbit, and Theorem~\ref{thm:periodic} shows that the count then drops by at least a factor $q^m$. This is the gap located by Tanaka \cite[Remark~1.4]{Tanaka}; Theorem~\ref{thm:dichotomy} shows that it is the only gap.
\end{remark}
\section{An oscillating \texorpdfstring{$4\times4\times4$}{4x4x4} tensor}\label{sec:t2}

\subsection{The tensor}

Let $K=\FF_{q^2}$ and write $\bar v=v^q$ for the nontrivial automorphism of $K/\Fq$. Define
\begin{equation}\label{eq:T2}
B\colon K^2\times K^2\longrightarrow K^2,\qquad B\big((\lambda,\gamma),(u,v)\big)=\big(\lambda v,\ \lambda u+\gamma\bar v\big).
\end{equation}
Since $v\mapsto\bar v$ is $\Fq$-linear, $B$ is $\Fq$-bilinear. Choosing an $\Fq$-basis of $K$ identifies $K^2$ with $\Fq^4$, and $B$ becomes a tensor $T_2$ of format $4\times4\times4$ over $\Fq$. Different bases give equivalent tensors, so by Lemma~\ref{lem:ARbasic}(3) nothing below depends on the choice.

\begin{example}[Explicit coordinates, $q$ odd]\label{ex:T2odd}
Let $q$ be odd and $\varepsilon\in\Fq$ a non-square, $K=\Fq(\theta)$ with $\theta^2=\varepsilon$, so $\overline{\alpha+\beta\theta}=\alpha-\beta\theta$. Write $\lambda=\lambda_0+\lambda_1\theta$, $\gamma=\gamma_0+\gamma_1\theta$, $u=u_0+u_1\theta$, $v=v_0+v_1\theta$. Then $B(x,y)=M(x)y$ with $x=(\lambda_0,\lambda_1,\gamma_0,\gamma_1)$, $y=(u_0,u_1,v_0,v_1)$ and
\[
M(x)=\begin{pmatrix}
0&0&\lambda_0&\varepsilon\lambda_1\\
0&0&\lambda_1&\lambda_0\\
\lambda_0&\varepsilon\lambda_1&\gamma_0&-\varepsilon\gamma_1\\
\lambda_1&\lambda_0&\gamma_1&-\gamma_0
\end{pmatrix}.
\]
For $q$ even one takes $K=\Fq(\theta)$ with $\theta^2+\theta+\zeta=0$, where $\zeta\in\Fq$ has absolute trace $1$, so that $\bar\theta=\theta+1$; the matrix is then obtained in the same way.
\end{example}

The upper-left $2\times2$ block of $M(x)$ is zero, the off-diagonal blocks are the matrix of multiplication by $\lambda$, and the lower-right block is the matrix of $v\mapsto\gamma\bar v$. This block shape is what makes the tensor small and its zero set computable.

\subsection{Point counts}

\begin{theorem}\label{thm:T2}
Let $e=q^m$.
\begin{enumerate}
\item If $m$ is odd, $\#Z(\Fqm)=3e^4-2e^2$, so $\AR_{\Fqm}(T_2)=4-\log_e(3-2e^{-2})$.
\item If $m$ is even, $\#Z(\Fqm)=2e^5+3e^4-6e^3+2e^2$, so $\AR_{\Fqm}(T_2)=3-\log_e(2+3e^{-1}-6e^{-2}+2e^{-3})$.
\item $\GR(T_2)=3$. The variety $Z_{\Fb}$ has exactly four irreducible components: two top components $C_1$, $C_2$ of dimension $5$, which Frobenius swaps, and two rational components of dimension $4$.
\end{enumerate}
In particular $\AR_{\Fqm}(T_2)>4-\log_{q^m}3$ for odd $m$ and $\AR_{\Fqm}(T_2)<3-\log_{q^m}2$ for even $m$; the analytic rank tends to $4$ along odd $m$ and to $3$ along even $m$.
\end{theorem}

\begin{proof}
Let $E=\Fqm$. Base change to $E$ replaces $K$ by the $E$-algebra $A=K\otimes_{\Fq}E$, the products in \eqref{eq:T2} by the multiplication of $A$, and $v\mapsto\bar v$ by $\tau=\sigma\otimes\mathrm{id}_E$. So $Z(E)$ is the set of $(\lambda,\gamma,u,v)\in A^4$ with $\lambda v=0$ and $\lambda u+\gamma\tau(v)=0$.

(1) If $m$ is odd, $A$ is the field $L=\FF_{q^{2m}}$ and $\tau$ is a field automorphism of $L$ (Lemma~\ref{lem:tensorfields} with $g=1$). Put $Q=|L|=e^2$. If $\lambda\ne0$, then $v=0$, hence $\lambda u=0$ and $u=0$, while $\gamma$ is free: $(Q-1)Q$ points. If $\lambda=0$, the conditions reduce to $\gamma\tau(v)=0$, that is $\gamma=0$ or $v=0$, with $u$ free: $(2Q-1)Q$ points. The total is $3Q^2-2Q=3e^4-2e^2$.

(2) If $m$ is even, Lemma~\ref{lem:tensorfields} with $k=2\mid m$ gives $A\cong E\times E$ with $\tau$ the swap. Writing $\lambda=(\lambda_1,\lambda_2)$ and so on, the equations become
\begin{equation}\label{eq:T2split}
\lambda_1v_1=0,\qquad\lambda_2v_2=0,\qquad\lambda_1u_1+\gamma_1v_2=0,\qquad\lambda_2u_2+\gamma_2v_1=0 .
\end{equation}
We evaluate \eqref{eq:countrank}, summing $e^{\dim\ker M(x)}$ over $x=(\lambda,\gamma)\in E^4$. Let $S=\{i:\lambda_i=0\}$.
\begin{itemize}
\item $S=\emptyset$: $v_1=v_2=0$ and then $u_1=u_2=0$; the kernel is $0$. There are $(e-1)^2e^2$ such $x$.
\item $S=\{1\}$: $v_2=0$, then the third equation holds, $u_2=-\gamma_2v_1/\lambda_2$, and $u_1,v_1$ are free: the kernel has dimension $2$. There are $(e-1)e^2$ such $x$; the case $S=\{2\}$ is symmetric.
\item $S=\{1,2\}$: the equations are $\gamma_1v_2=0$ and $\gamma_2v_1=0$; $u_1,u_2$ are free, $v_2$ is free iff $\gamma_1=0$ and $v_1$ is free iff $\gamma_2=0$. Summing over $\gamma$ gives $e^2\big(e+(e-1)\big)^2=e^2(2e-1)^2$.
\end{itemize}
The total is $(e-1)^2e^2+2(e-1)e^2\cdot e^2+e^2(2e-1)^2=2e^5+3e^4-6e^3+2e^2$.

(3) Over $\Fb$ we use \eqref{eq:T2split} with $E=\Fb$ (Lemma~\ref{lem:splitFbar}), and Theorem~\ref{thm:strat}. The computation in (2) shows that $\operatorname{rank}M(x)$ equals $4$ if $S=\emptyset$, $2$ if $|S|=1$, and $\#\{i:\gamma_i\ne0\}$ if $S=\{1,2\}$. Let $Y\subseteq\A^4$ be irreducible and let $S$ be the set of $i$ with $\lambda_i\equiv0$ on $Y$; at a generic point of $Y$ exactly the $\lambda_i$ with $i\in S$ vanish.
\begin{itemize}
\item If $S=\emptyset$, then $\nu(Y)\ge r(Y)=4$.
\item If $|S|=1$, then $Y\subseteq H_i=\{\lambda_i=0\}$, so $\codim Y\ge1$, and $r(Y)=2$; hence $\nu(Y)\ge3$, with equality iff $Y=H_i$.
\item If $S=\{1,2\}$, let $G_0=\{i:\gamma_i\equiv0\text{ on }Y\}$. Then $Y\subseteq\{\lambda=0,\ \gamma_{G_0}=0\}$, so $\codim Y\ge2+|G_0|$, and $r(Y)=2-|G_0|$; hence $\nu(Y)\ge4$.
\end{itemize}
So $\GR(T_2)=3$ and the minimisers are $H_1$ and $H_2$. The top components are
\begin{gather*}
C_1=K(H_1)=\{\lambda_1=0,\ v_2=0,\ \lambda_2u_2+\gamma_2v_1=0\},\\ C_2=K(H_2)=\{\lambda_2=0,\ v_1=0,\ \lambda_1u_1+\gamma_1v_2=0\};
\end{gather*}
the right-hand sides are irreducible of dimension $5$ (an irreducible quadric in a linear space of dimension $6$), and they contain the kernel bundles, which also have dimension $5$, so the closures are equal. By Lemma~\ref{lem:splitFbar}, Frobenius acts on split coordinates by $(w_1,w_2)\mapsto(w_2^q,w_1^q)$, so it maps $H_1$ to $H_2$ and $C_1$ to $C_2$.

For the remaining components: by the proof of Theorem~\ref{thm:strat}, every component is $K(Y)$ for some irreducible $Y$ with $r(Y)$ equal to the rank on a dense subset of $Y$. The candidates with $\nu(Y)=4$ are $Y=\A^4$, giving $A_0=\{u=v=0\}$; $Y=\{\lambda=0\}$, giving $\{\lambda=0,v=0\}=C_1\cap C_2$; $Y=\{\lambda=0,\gamma_i=0\}$ and $Y=\{\lambda_i=0,\gamma_j=0\}$, whose kernel bundles lie in $C_1$ or $C_2$ (substitute into the equations of $C_1$, $C_2$); and $Y=\{\lambda=\gamma=0\}$, giving $B_0=\{\lambda=\gamma=0\}$. Strata of value $\ge5$ give sets of dimension $\le3$ that lie in one of the sets already listed (a direct check from \eqref{eq:T2split}). The sets $A_0$ and $B_0$ are not contained in $C_1\cup C_2$ (they contain points with $\lambda_1\lambda_2\ne0$, respectively with $v_1v_2\ne0$), so they are components; both are defined over $\Fq$ because they are the zero sets $\{y=0\}$ and $\{x=0\}$.

The final inequalities: $3-2e^{-2}<3$, and $2+3e^{-1}-6e^{-2}+2e^{-3}>2$ because $3e^2-6e+2>0$ for $e\ge2$.
\end{proof}

\begin{corollary}\label{cor:CYfails}
For every finite field $\Fq$, Theorem~4.3 of \cite{ChenYe} fails for bilinear maps: $\AR_{\Fqm}(T_2)$ has no limit. Together with \cite[Corollary~1.2]{Tanaka}, the no-limit phenomenon occurs in every order $d\ge3$.
\end{corollary}

\begin{remark}[The Frobenius-stable partition of $T_2$]\label{rem:T2pieces}
In the notation of Theorem~\ref{thm:periodic}, $N=2$, $\delta(m)=1$ for odd $m$ and $0$ for even $m$, $\kappa(\text{even})=2$ and $\kappa(\text{odd})=3$. The three $4$-dimensional $\Frob$-stable pieces that carry the count $3e^4$ for odd $m$ are the open parts of $A_0=\{y=0\}$, $B_0=\{x=0\}$ and $C_1\cap C_2=\{\lambda=0,v=0\}$; they correspond to the three cases $\lambda\ne0$; $\lambda=0,\gamma=0$; $\lambda=0,v=0$ in the proof of (1). The amplitude $\limsup-\liminf=1$ is the minimum allowed by Theorem~\ref{thm:dichotomy}(2), and also the maximum allowed by Corollary~\ref{cor:amplitude} in format $4\times4\times4$ with $\GR=3$.
\end{remark}

\begin{remark}[Ratio at $m=1$]\label{rem:T2ratio}
For $q\ge3$, $\AR_{\Fq}(T_2)=4-\log_q(3-2q^{-2})>3=\GR(T_2)$, since $3-2q^{-2}<q$. So already in format $4\times4\times4$ the analytic rank over the ground field can exceed the geometric rank; the ratio tends to $4/3$ as $q\to\infty$. For $q=2$ the ratio is $2.678/3<1$. The family of Section~\ref{sec:chains} achieves ratios close to $4/3$ over every field, including $\FF_2$.
\end{remark}

\subsection{Numerical values}

Table~\ref{tab:T2} lists the exact counts and analytic ranks for $q=2$ and $q=3$; each count was also obtained by direct enumeration (Section~\ref{sec:comp}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & $\#Z(\FF_{2^m})$ & $\AR_{\FF_{2^m}}(T_2)$ & $\#Z(\FF_{3^m})$ & $\AR_{\FF_{3^m}}(T_2)$\\
\midrule
1 & 40 & 2.6781 & 225 & 3.0701\\
2 & 2464 & 2.3666 & 133569 & 2.6285\\
3 & 12160 & 3.4767 & 1592865 & 3.6669\\
4 & 2269696 & 2.7215 & 7099533441 & 2.8382\\
5 & 3143680 & 3.6832 & 10460235105 & 3.8000\\
6 & 2196250624 & 2.8279 & 412627229338689 & 2.8945\\
\bottomrule
\end{tabular}
\caption{The tensor $T_2$ over $\FF_{2^m}$ and $\FF_{3^m}$. Odd rows approach $4$, even rows approach $3$.}
\label{tab:T2}
\end{table}
\section{Gated Frobenius chains}\label{sec:chains}

\subsection{Definition}

\begin{definition}\label{def:chain}
Let $\Gamma\colon\Fq^{c_x}\times\Fq^{N_v}\to\Fq^{N_u}$ be a bilinear map, with $N_u,N_v\ge1$ and $c_x\ge0$, and let $k\ge1$. Put $K=\FF_{q^k}$, $\sigma(v)=v^q$ (applied coordinatewise on $K^{N_v}$), and let $\Gamma_K$ be the $K$-bilinear extension of $\Gamma$. The \emph{gated chain} $T_{\Gamma,k}$ is the $\Fq$-bilinear map
\begin{gather*}
B\colon\big(K\times K^{c_x}\big)\times\big(K^{N_u}\times K^{N_v}\big)\longrightarrow K^{N_v}\times K^{N_u},\\
B\big((\lambda,\gamma),(u,v)\big)=\big(\lambda v,\ \lambda u+\Gamma_K(\gamma,\sigma(v))\big),
\end{gather*}
a $3$-tensor over $\Fq$ of format $\big(k(1+c_x),\,kn,\,kn\big)$ with $n=N_u+N_v$. When $\Gamma$ is the multiplication $\Fq\times\Fq\to\Fq$ ($c_x=N_u=N_v=1$) we write $T_k=T_{\Gamma,k}$; it has format $2k\times2k\times2k$, and $T_2$ is the tensor of Section~\ref{sec:t2}.
\end{definition}

The scalar $\lambda$ gates the chain: where $\lambda\ne0$, the coordinates $v$ are forced to vanish and $u$ absorbs the coupling term; where $\lambda=0$, the coordinates $u,v$ are free except for the coupling $\Gamma(\gamma,\sigma(v))=0$ between a site and the next.

For a subset $S$ of a cyclic group $\ZZ/g$ we write
\[
\gr(S)=\#\{i\in S:\ i+1\in S\},\qquad \runs(S)=|S|-\gr(S).
\]
If $\emptyset\ne S\ne\ZZ/g$, then $\runs(S)$ is the number of maximal cyclic intervals contained in $S$, so $1\le\runs(S)\le\min(|S|,g-|S|)$; and $\runs(\emptyset)=\runs(\ZZ/g)=0$.

\subsection{The number of zeros}

For a finite field $L$ write $z_\Gamma(L)=\#\{(\gamma,v)\in L^{c_x}\times L^{N_v}:\ \Gamma(\gamma,v)=0\}$.

\begin{theorem}\label{thm:chaincount}
Let $e=q^m$, $g=\gcd(m,k)$, $L=\FF_{q^{\mathrm{lcm}(m,k)}}$ and $Q=|L|=e^{k/g}$. Then
\[
\#Z_{T_{\Gamma,k}}(\Fqm)=\sum_{S\subseteq\ZZ/g}(Q-1)^{g-|S|}\,Q^{\,c_x(g-|S|)+N_u|S|+(c_x+N_v)\runs(S)}\ z_\Gamma(L)^{\gr(S)} .
\]
\end{theorem}

\begin{proof}
Let $E=\Fqm$ and $A=K\otimes_{\Fq}E$. As in the proof of Theorem~\ref{thm:T2}, $Z(E)$ is the set of $(\lambda,\gamma,u,v)\in A\times A^{c_x}\times A^{N_u}\times A^{N_v}$ with $\lambda v=0$ and $\lambda u+\Gamma_A(\gamma,\tau(v))=0$, where $\tau=\sigma\otimes\mathrm{id}$. Transport everything to $L^g$ by the isomorphism $\Psi$ of Lemma~\ref{lem:tensorfields}. Since $\Psi$ is an algebra isomorphism and $\Gamma$ has coefficients in $\Fq$, $\Gamma_A$ is computed site by site: writing $\lambda=(\lambda_j)_{j\in\ZZ/g}$ with $\lambda_j\in L$ and similarly for the other variables, the equations are
\[
\lambda_jv_j=0,\qquad \lambda_ju_j+\Gamma_L(\gamma_j,\tau(v)_j)=0\qquad(j\in\ZZ/g),
\]
where $\tau(v)_j=v_{j+1}$ for $j\ne g-1$ and $\tau(v)_{g-1}=\rho(v_0)$ with $\rho\in\Gal(L/E)$ (applied coordinatewise). Fix $S=\{j:\lambda_j=0\}$; there are $(Q-1)^{g-|S|}$ choices of $\lambda$ with this zero set.
\begin{itemize}
\item For $j\notin S$: $v_j=0$, then $u_j=-\lambda_j^{-1}\Gamma_L(\gamma_j,\tau(v)_j)$ is determined, and $\gamma_j$ is free: a factor $Q^{c_x}$.
\item For $j\in S$: $u_j$ is free (a factor $Q^{N_u}$), and the condition is $\Gamma_L(\gamma_j,\tau(v)_j)=0$.
\end{itemize}
The vector $\tau(v)_j$ involves only $v_{j+1}$. If $j\in S$ and $j+1\notin S$, then $v_{j+1}=0$, the condition holds, and $\gamma_j$ is free. If $j\in S$ and $j+1\in S$, then $v_{j+1}$ occurs in no other equation (its own site has $\lambda_{j+1}=0$), and the pair $(\gamma_j,\tau(v)_j)$ ranges over the zero set of $\Gamma$ over $L$; since $\rho$ is a bijection of $L^{N_v}$, the number of admissible pairs $(\gamma_j,v_{j+1})$ is $z_\Gamma(L)$. Finally, for $j'\in S$ with $j'-1\notin S$, the vector $v_{j'}$ is constrained by nothing and is free. The numbers of $j\in S$ with $j+1\notin S$ and of $j'\in S$ with $j'-1\notin S$ both equal $\runs(S)$. Multiplying the factors and summing over $S$ gives the formula.
\end{proof}

For $T_k$ we have $c_x=N_u=N_v=1$ and $z_\Gamma(L)=2Q-1$, and Theorem~\ref{thm:chaincount} reads
\begin{equation}\label{eq:Pg}
\#Z_{T_k}(\Fqm)=P_g(Q),\qquad P_g(Q)=\sum_{S\subseteq\ZZ/g}(Q-1)^{g-|S|}\,Q^{\,g+2|S|-2\gr(S)}\,(2Q-1)^{\gr(S)} .
\end{equation}
For example $P_1(Q)=(Q-1)Q+Q(2Q-1)=3Q^2-2Q$ and $P_2(Q)=(Q-1)^2Q^2+2(Q-1)Q^4+Q^2(2Q-1)^2=2Q^5+3Q^4-6Q^3+2Q^2$, which recovers Theorem~\ref{thm:T2}: for $k=2$ and $m$ odd, $g=1$ and $Q=e^2$; for $m$ even, $g=2$ and $Q=e$.

\begin{lemma}\label{lem:Pglead}
For $g\ge1$, $P_g$ is a polynomial of degree $2g+\lfloor g/2\rfloor$ with positive leading coefficient
\[
\kappa_g=\begin{cases}3g,& g\text{ odd},\\ 2,& g\text{ even}.\end{cases}
\]
\end{lemma}

\begin{proof}
The term of $S$ has degree $(g-|S|)+(g+2|S|-2\gr(S))+\gr(S)=2g+\runs(S)$ and leading coefficient $2^{\gr(S)}$. For $g=1$ both $S=\emptyset$ and $S=\{0\}$ have $\runs=0$, with coefficients $1$ and $2$. For $g\ge2$ the maximum of $\runs(S)$ is $\lfloor g/2\rfloor$, because $S$ consists of $\runs(S)$ cyclic intervals separated by at least $\runs(S)$ gaps. If $g$ is even the maximum is attained exactly by the two alternating sets, with $\gr=0$. If $g=2r+1$ is odd, a set with $r$ runs has $r$ runs and $r$ gaps whose lengths add up to $2r+1$, so exactly one run or one gap has length $2$ and all others have length $1$: there are $g$ sets with a run of length $2$ (each with $\gr=1$) and $g$ sets with a gap of length $2$ (each with $\gr=0$), contributing $2g+g=3g$.
\end{proof}

The first six polynomials are
\begin{align*}
P_1(Q)&=3Q^2-2Q,\\
P_2(Q)&=2Q^5+3Q^4-6Q^3+2Q^2,\\
P_3(Q)&=9Q^7-6Q^6-9Q^5+9Q^4-2Q^3,\\
P_4(Q)&=2Q^{10}+24Q^9-45Q^8+12Q^7+18Q^6-12Q^5+2Q^4,\\
P_5(Q)&=15Q^{12}+35Q^{11}-147Q^{10}+135Q^9-20Q^8-30Q^7+15Q^6-2Q^5,\\
P_6(Q)&=2Q^{15}+63Q^{14}-36Q^{13}-294Q^{12}+522Q^{11}-315Q^{10}\\
&\quad+30Q^9+45Q^8-18Q^7+2Q^6 .
\end{align*}
In each case the leading coefficient is $\kappa_g$, the lowest term is $(-1)^g2Q^g$ (it comes from $S=\ZZ/g$, where the term is $Q^g(2Q-1)^g$, together with $S=\emptyset$), and $P_g(1)=1$. For example $P_3(8)=17042432$ is the number of zeros of $T_3$ over $\FF_8$, in agreement with direct enumeration.

\subsection{Geometric rank}

\begin{theorem}\label{thm:chainGR}
For every $\Gamma$ and $k\ge1$,
\[
\GR(T_{\Gamma,k})=\min_{S\subseteq\ZZ/k}V(S),\qquad V(S)=n\,(k-|S|)+|S|+\gr(S)\,\GR(\Gamma).
\]
The top components are the kernel bundles $K(Y)$ over the sets
\[
Y_{S,W}=\{\lambda_j=0\ (j\in S),\ \ \gamma_j\in W_j\ (j\in S,\ j+1\in S)\}
\]
in split coordinates, where $S$ minimises $V$ and each $W_j$ is an irreducible subvariety of $\A^{c_x}$ minimising $\codim W+r_\Gamma(W)$ for $\Gamma$ (with $\gamma$ as the first slot). Frobenius maps $Y_{S,W}$ to $Y_{S+1,W'}$ with $W'_{j+1}=\Frob(W_j)$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:splitFbar}, over $\Fb$ the tensor becomes the cyclic chain of $k$ sites with equations $\lambda_jv_j=0$ and $\lambda_ju_j+\Gamma(\gamma_j,v_{j+1})=0$, $j\in\ZZ/k$, with $\lambda_j\in\Fb$, $\gamma_j\in\Fb^{c_x}$, $u_j\in\Fb^{N_u}$, $v_j\in\Fb^{N_v}$. Let $Y$ be irreducible in $x$-space and let $S$ be the set of $j$ with $\lambda_j\equiv0$ on $Y$. At a point $x$ of $Y$ where $\lambda_j\ne0$ for $j\notin S$, the computation in the proof of Theorem~\ref{thm:chaincount} (with $L=\Fb$, $g=k$, $\rho=\mathrm{id}$) shows
\[
\dim\ker M(x)=N_u|S|+N_v|S|-\sum_{j\in G(S)}\operatorname{rank}\Gamma(\gamma_j,\cdot),\qquad G(S)=\{j\in S:\ j+1\in S\},
\]
because the only constraints on the free coordinates $v_{j+1}$, $j\in G(S)$, are $\Gamma(\gamma_j,v_{j+1})=0$, and these involve disjoint sets of variables. Hence
\[
r(Y)=n(k-|S|)+\sum_{j\in G(S)}r_\Gamma(W_j),
\]
where $W_j$ is the closure of the projection of $Y$ to the $\gamma_j$-coordinates and $r_\Gamma(W_j)$ is the generic rank of $\Gamma(\gamma,\cdot)$ on $W_j$; the generic ranks are attained simultaneously on a dense open subset of $Y$. Moreover $Y\subseteq\{\lambda_S=0\}\cap\prod_jW_j$, so $\codim Y\ge|S|+\sum_{j\in G(S)}\codim W_j$. Therefore
\[
\nu(Y)\ \ge\ n(k-|S|)+|S|+\sum_{j\in G(S)}\big(\codim W_j+r_\Gamma(W_j)\big)\ \ge\ V(S),
\]
using Theorem~\ref{thm:strat}(2) for $\Gamma$. Equality holds for $Y=Y_{S,W}$ with minimising $W_j$, so $\GR(T_{\Gamma,k})=\min_SV(S)$ by Theorem~\ref{thm:strat}(2), and the top components are as stated by Theorem~\ref{thm:strat}(3): a minimiser $Y$ must have equality everywhere, so its generic $\lambda$-zero set $S$ minimises $V$, each $W_j$ is a minimiser for $\Gamma$, and $Y$ equals the irreducible set $Y_{S,W}$, which contains it and has the same codimension. The action of Frobenius is Lemma~\ref{lem:splitFbar}.
\end{proof}

\begin{corollary}\label{cor:chainGRbounds}
Let $h=\GR(\Gamma)$. Then $\GR(T_{\Gamma,k})\ge k\cdot\min\{(n+1)/2,\ 1+h\}$, with equality when $k$ is even.
\end{corollary}

\begin{proof}
For $S=\ZZ/k$, $V(S)=k(1+h)$; for $S=\emptyset$, $V(S)=nk\ge k(n+1)/2$. Otherwise $V(S)=nk-(n-1)|S|+h(|S|-\runs(S))$ with $1\le\runs(S)\le\min(|S|,k-|S|)$. If $|S|\le k/2$, then $V(S)\ge nk-(n-1)|S|\ge k(n+1)/2$. If $|S|\ge k/2$, then $V(S)\ge(n-h)k+(2h-n+1)|S|$, a linear function of $|S|$ whose values at $|S|=k/2$ and $|S|=k$ are $k(n+1)/2$ and $k(1+h)$. For even $k$ the alternating set has $V=k(n+1)/2$ and $\ZZ/k$ has $V=k(1+h)$.
\end{proof}

\subsection{Limits along gcd classes}

\begin{theorem}\label{thm:chainlimit}
Suppose that $\AR_{\FF_{q^j}}(\Gamma)\to\GR(\Gamma)$ as $j\to\infty$ (for instance, $\Gamma$ has a rational top component). Let $1\le g\le k$ with $g\mid k$. Then, as $m\to\infty$ with $\gcd(m,k)=g$,
\[
\AR_{\Fqm}(T_{\Gamma,k})\longrightarrow\frac kg\ \min_{S\subseteq\ZZ/g}\Big[n(g-|S|)+|S|+\gr(S)\,\GR(\Gamma)\Big].
\]
For $g=k$ the limit is $\GR(T_{\Gamma,k})$.
\end{theorem}

\begin{proof}
Put $h=\GR(\Gamma)$. By hypothesis and Lemma~\ref{lem:bias}, $z_\Gamma(L)=Q^{c_x+N_v-h+o(1)}$ as $Q=|L|\to\infty$, and in fact $z_\Gamma(L)=\Theta(Q^{c_x+N_v-h})$ by Theorem~\ref{thm:periodic} applied to $\Gamma$ along the extensions $L$. In Theorem~\ref{thm:chaincount} the term of $S$ is therefore $\Theta(Q^{\epsilon(S)})$ with
\begin{gather*}
\epsilon(S)=(g-|S|)+c_x(g-|S|)+N_u|S|+(c_x+N_v)\runs(S)+\gr(S)(c_x+N_v-h)\\=g(1+c_x+n)-V_g(S),
\end{gather*}
where $V_g(S)=n(g-|S|)+|S|+\gr(S)h$; here we used $\runs(S)+\gr(S)=|S|$. All terms are positive, so $\#Z(\Fqm)=\Theta(Q^{g(1+c_x+n)-\min_SV_g(S)})$. Since $\log_eQ=k/g$ and the tensor has $a+b=k(1+c_x+n)$,
\[
\AR_{\Fqm}(T_{\Gamma,k})=k(1+c_x+n)-\frac kg\big(g(1+c_x+n)-\min_SV_g(S)\big)+O(1/m),
\]
which is the claim. For $g=k$ the minimum is $\GR(T_{\Gamma,k})$ by Theorem~\ref{thm:chainGR}.
\end{proof}

\subsection{The family \texorpdfstring{$T_k$}{Tk}}

\begin{theorem}\label{thm:Tk}
Let $k\ge1$, $e=q^m$, $g=\gcd(m,k)$, $Q=e^{k/g}$.
\begin{enumerate}
\item $\#Z_{T_k}(\Fqm)=P_g(Q)$ with $P_g$ as in \eqref{eq:Pg}. In particular $\#Z(\Fqm)=3e^{2k}-2e^k$ when $\gcd(m,k)=1$.
\item $\AR_{\Fqm}(T_k)=2k-\frac kg\lfloor g/2\rfloor-\frac{\log\kappa_g}{m\log q}+O(e^{-k/g})$, with $\kappa_g$ as in Lemma~\ref{lem:Pglead}. So the limit along $\gcd(m,k)=g$ is $2k-(k/g)\lfloor g/2\rfloor$.
\item $\GR(T_k)=2k-\lfloor k/2\rfloor$.
\item The top components of $T_k$ over $\Fb$: for $k=1$ there are three, all rational; for $k$ even there are two, swapped by Frobenius and defined over $\FF_{q^2}$; for $k\ge3$ odd there are $3k$, forming three Frobenius orbits of length $k$, each defined over $\FF_{q^k}$ and over no smaller field.
\item In the notation of Theorem~\ref{thm:periodic}, the function $\delta$ is
\[
\delta(m)=\Big\lfloor\frac k2\Big\rfloor-\frac kg\Big\lfloor\frac g2\Big\rfloor\qquad(g=\gcd(m,k)).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) is Theorem~\ref{thm:chaincount}; for $g=1$, $P_1(Q)=3Q^2-2Q$ with $Q=e^k$. (2) By Lemma~\ref{lem:Pglead}, $P_g(Q)=\kappa_gQ^{2g+\lfloor g/2\rfloor}(1+O(1/Q))$, so
\[
\AR=4k-\frac kg\Big(2g+\Big\lfloor\frac g2\Big\rfloor\Big)-\log_e\kappa_g+O(1/Q).
\]
(3) By Theorem~\ref{thm:chainGR} with $n=2$ and $\GR(\Gamma)=1$, $V(S)=2k-|S|+\gr(S)=2k-\runs(S)$ for $S\ne\ZZ/k$ and $V(\ZZ/k)=2k$; the maximum of $\runs$ is $\lfloor k/2\rfloor$ (proof of Lemma~\ref{lem:Pglead}). (4) For multiplication $\Gamma(\gamma,v)=\gamma v$ the minimisers $W$ of $\codim W+r_\Gamma(W)=1$ are $W=\A^1$ and $W=\{0\}$. So the top components are indexed by pairs $(S,\varepsilon)$ with $S$ a minimiser of $V$ and $\varepsilon\colon G(S)\to\{\text{free},\text{zero}\}$. For $k=1$, $V(\emptyset)=V(\{0\})=2$ and $G(\{0\})=\{0\}$, giving three components $K(\A^2)$, $K(\{\lambda=0\})$, $K(\{\lambda=\gamma=0\})$, all defined over $\Fq$. For $k$ even the minimisers are the two alternating sets, with $G(S)=\emptyset$, and Frobenius (the shift) exchanges them. For $k=2r+1\ge3$ the minimisers are the $2k$ sets of Lemma~\ref{lem:Pglead}; the $k$ sets with a run of length $2$ have $|G(S)|=1$ and give two components each, and the $k$ sets with a gap of length $2$ give one each. The shift acts freely on each of the three families (a set with a single distinguished run or gap is not invariant under a nontrivial rotation), and it preserves the choice ``free/zero''. So there are three orbits of length $k$, and a component is fixed by $\Frob^j$ iff $k\mid j$. (5) follows from (2) and (3), since $\delta(m)$ is the limit of $\AR-\GR$ along the class of $m$.
\end{proof}

\begin{remark}\label{rem:Tkperiod}
For every $k$, $\delta(m)=\lfloor k/2\rfloor-\frac kg\lfloor g/2\rfloor$ depends on $g=\gcd(m,k)$, so a valid period is $N=k$. For $k$ even, $\delta(m)=0$ iff $g$ is even iff $m$ is even, so convergence to $\GR$ holds exactly along even $m$, even though $\delta$ takes several nonzero values along odd $m$: for $k=6$ the limits along $\gcd(m,6)=1,2,3,6$ are $12,9,10,9$. For $k$ odd, $\delta(m)=0$ iff $g=k$, that is iff $k\mid m$.
\end{remark}

\begin{corollary}[Amplitude]\label{cor:Tkamp}
$\limsup_m\AR_{\Fqm}(T_k)-\liminf_m\AR_{\Fqm}(T_k)=\lfloor k/2\rfloor$, while $\GR(T_k)=2k-\lfloor k/2\rfloor$. So oscillating $3$-tensors exist with amplitude $A$ and geometric rank $3A$ for every $A\ge1$ ($k=2A$), and with amplitude $A$ and $\GR=3A+2$ ($k=2A+1$).
\end{corollary}

\begin{proof}
The largest limit is $2k$, at $g=1$, and the smallest is $\GR(T_k)$.
\end{proof}

\begin{theorem}[Long intervals of limit points]\label{thm:limitsets}
For a prime $p$ put $c_p=1$ if $p=2$ and $c_p=(p-1)/2$ if $p$ is odd. Let $p_1<\dots<p_j$ be the first $j$ primes and $T=T_{p_1}\oplus\dots\oplus T_{p_j}$. Then the set of limit points of $(\AR_{\Fqm}(T))_m$ is
\begin{gather*}
\Big\{\GR(T)+\sum_{i\in I}c_{p_i}:\ I\subseteq\{1,\dots,j\}\Big\}=\{\GR(T),\GR(T)+1,\dots,\GR(T)+s_j\},\\ s_j=\sum_{i\le j}c_{p_i},
\end{gather*}
an interval of $s_j+1$ consecutive integers. In particular, for every $r$ there is a $3$-tensor over $\Fq$ whose analytic rank has at least $r$ distinct limit points.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:Tk}(5), $\delta_{T_p}(m)=\lfloor p/2\rfloor-\frac pg\lfloor g/2\rfloor$ with $g=\gcd(m,p)\in\{1,p\}$, which is $c_p$ if $p\nmid m$ and $0$ if $p\mid m$. By Corollary~\ref{cor:directsum}, $\delta_T(m)=\sum_ic_{p_i}[p_i\nmid m]$. For $I\subseteq\{1,\dots,j\}$ the integer $m_I=\prod_{i\notin I}p_i$ is divisible exactly by the $p_i$ with $i\notin I$, so $\delta_T(m_I)=\sum_{i\in I}c_{p_i}$; by Theorem~\ref{thm:dichotomy}(3) the limit points are exactly these subset sums. A sequence $c_1\le c_2\le\dots$ of positive integers has all integers in $[0,\sum_{i\le j}c_i]$ as subset sums if $c_1=1$ and $c_i\le1+\sum_{l<i}c_l$ for all $i$ (induction on $j$). Here $c_{p_1}=c_{p_2}=1$, and for $i\ge3$ Bertrand's postulate \cite[Theorem~418]{HardyWright} gives $p_i<2p_{i-1}$, hence $c_{p_i}=(p_i-1)/2\le p_{i-1}-1=2c_{p_{i-1}}$; by the induction hypothesis $c_{p_{i-1}}\le1+\sum_{l<i-1}c_{p_l}$, so $c_{p_i}\le1+\sum_{l<i}c_{p_l}$.
\end{proof}

For example, $T_2\oplus T_3\oplus T_5\oplus T_7$ is a $34\times34\times34$ tensor with $\GR=3+5+8+11=27$ whose analytic rank has the eight limit points $27,28,\dots,34$.

Table~\ref{tab:Tk} shows $\AR_{\FF_{2^m}}(T_k)$ for small $k$ and $m$, computed from Theorem~\ref{thm:Tk}(1); the convergence inside each gcd class is slow because of the term $\log_e\kappa_g$.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}c|cccccccccccc|l@{}}
\toprule
$k\backslash m$ & 1&2&3&4&5&6&7&8&9&10&11&12& limits by $g$\\
\midrule
2 & 2.68&2.37&3.48&2.72&3.68&2.83&3.77&2.87&3.82&2.90&3.86&2.92 & $4,3$\\
3 & 4.54&5.22&3.99&5.60&5.68&4.47&5.77&5.80&4.65&5.84&5.86&4.74 & $6,5$\\
4 & 6.48&5.44&7.47&5.57&7.68&5.83&7.77&5.87&7.82&5.90&7.86&5.92 & $8,6,6$\\
5 & 8.45&9.21&9.47&9.60&7.20&9.74&9.77&9.80&9.82&7.61&9.86&9.87 & $10,8$\\
6 & 10.43&8.48&8.95&8.75&11.68&8.74&11.77&8.87&9.65&8.90&11.86&8.92 & $12,9,10,9$\\
\bottomrule
\end{tabular}
\caption{$\AR_{\FF_{2^m}}(T_k)$. The last column lists $2k-(k/g)\lfloor g/2\rfloor$ for $g=1,2,\dots$ running over the divisors of $k$; $\GR(T_k)$ is the smallest value.}
\label{tab:Tk}
\end{table}

\begin{remark}\label{rem:sourcequestion}
Theorem~\ref{thm:Tk}(2) determines the limit along the intermediate classes $1<\gcd(m,k)<k$: it is $2k-(k/g)\lfloor g/2\rfloor$, exactly as the candidate rational strata (the sets $S$ that are unions of residue classes modulo $g$) suggest. The point that a heuristic count cannot control, namely the contribution of $\Fqm$-points on intersections of non-stable components, is handled here by an exact count: over $\Fqm$ the chain of $k$ sites collapses to a twisted chain of $g$ sites over $\FF_{q^{\mathrm{lcm}(m,k)}}$ (Lemma~\ref{lem:tensorfields}).
\end{remark}
\section{A worked example: the chain of length three}\label{sec:t3}

The tensor $T_3$ is the smallest member of the family in which the number of sites is odd, and it shows two features that $T_2$ does not: top components lying over minimisers of three different shapes (coming from two kinds of zero sets $S$), and a coupling $\Gamma$ with two minimisers. We work it out completely.

\subsection{The tensor}
Let $K=\FF_{q^3}$ and $\sigma(v)=v^q$. The tensor $T_3$ is the $\Fq$-bilinear map
\[
B\colon K^2\times K^2\to K^2,\qquad B\big((\lambda,\gamma),(u,v)\big)=\big(\lambda v,\ \lambda u+\gamma v^q\big),
\]
of format $6\times6\times6$. By Lemma~\ref{lem:splitFbar}, over $\Fb$ it becomes the cyclic chain with three sites $j\in\ZZ/3$, variables $\lambda_j,\gamma_j,u_j,v_j\in\Fb$, and equations
\[
\lambda_jv_j=0,\qquad\lambda_ju_j+\gamma_jv_{j+1}=0\qquad(j\in\ZZ/3).
\]
Frobenius acts by $(w_0,w_1,w_2)\mapsto(w_2^q,w_0^q,w_1^q)$ on each group of split coordinates, so it rotates the sites.

\subsection{Geometric rank and top components}
Here $n=2$ and $\Gamma$ is the multiplication $\Fq\times\Fq\to\Fq$, with $\GR(\Gamma)=1$. The function $V(S)=2(3-|S|)+|S|+\gr(S)$ of Theorem~\ref{thm:chainGR} takes the values
\[
V(\emptyset)=6,\qquad V(\{j\})=5,\qquad V(\{j,j+1\})=5,\qquad V(\ZZ/3)=6,
\]
since in $\ZZ/3$ every two-element set is a cyclic interval with $\gr=1$. So $\GR(T_3)=5$, against $a=b=c=6$. The multiplication map $\Gamma(\gamma,v)=\gamma v$ has two minimisers in the $\gamma$-slot: $W=\A^1$, with $\codim W=0$ and $r_\Gamma(W)=1$, and $W=\{0\}$, with $\codim W=1$ and $r_\Gamma(W)=0$. The minimisers of $\nu$ for $T_3$ are therefore the nine linear spaces
\begin{align*}
Y_j&=\{\lambda_j=0\},\\
Y'_j&=\{\lambda_j=\lambda_{j+1}=0\},\\
Y''_j&=\{\lambda_j=\lambda_{j+1}=0,\ \gamma_j=0\},
\end{align*}
for $j\in\ZZ/3$, and the top components are the nine kernel bundles over them, each of dimension $12-5=7$. Explicitly, at a generic point of $Y_j$ the equations force $v_{j+1}=v_{j+2}=0$ and determine $u_{j+1},u_{j+2}$, and leave $u_j,v_j$ free: $K(Y_j)$ is the closure of a rank-$2$ bundle over a space of dimension $5$. At a generic point of $Y'_j$ the free kernel coordinates are $u_j,u_{j+1},v_j$ (the coordinate $v_{j+1}$ is forced to vanish by $\gamma_jv_{j+1}=0$), so $K(Y'_j)$ is a rank-$3$ bundle over a space of dimension $4$; at a generic point of $Y''_j$ the coordinate $v_{j+1}$ is free as well, so $K(Y''_j)$ is a rank-$4$ bundle over a space of dimension $3$.

Frobenius maps $Y_j\mapsto Y_{j+1}$, $Y'_j\mapsto Y'_{j+1}$ and $Y''_j\mapsto Y''_{j+1}$. So the nine top components form three Frobenius orbits of length three, in accordance with Theorem~\ref{thm:Tk}, and none of them is defined over $\FF_{q^m}$ unless $3\mid m$.

\subsection{Counts}
By Theorem~\ref{thm:chaincount} and~\eqref{eq:Pg}, with $e=q^m$:
\begin{itemize}
\item if $3\mid m$, then $g=3$, $Q=e$ and
\[
\#Z_{T_3}(\Fqm)=P_3(e)=9e^7-6e^6-9e^5+9e^4-2e^3;
\]
\item if $3\nmid m$, then $g=1$, $Q=e^3$ and
\[
\#Z_{T_3}(\Fqm)=P_1(e^3)=3e^6-2e^3.
\]
\end{itemize}
Consequently
\begin{align*}
\AR_{\Fqm}(T_3)&=5-\log_e9-\log_e\Big(1-\tfrac{2}{3e}-\tfrac{1}{e^2}+\tfrac{1}{e^3}-\tfrac{2}{9e^4}\Big)&&(3\mid m),\\
\AR_{\Fqm}(T_3)&=6-\log_e3-\log_e\Big(1-\tfrac{2}{3e^3}\Big)&&(3\nmid m).
\end{align*}
The limit points are $5$ and $6$, and the amplitude is $\lfloor3/2\rfloor=1$. The leading coefficient $9=3g$ of $P_3$ counts the nine top components, and the leading coefficient $3$ of $P_1$ counts the three irreducible locally closed subsets of dimension $6$, defined over $\Fq$, that carry the leading term: the open set $\{\lambda_0\lambda_1\lambda_2\ne0\}$ of the subspace $\{v=0,\ u_j=-\lambda_j^{-1}\gamma_jv_{j+1}\}$, which contributes the term $(Q-1)Q$ of $P_1$, and the two components of $\{\lambda=0,\ \gamma v^q=0\}$ in $\Fq$-coordinates, namely $\{\lambda=0,\gamma=0\}$ and $\{\lambda=0,v=0\}$, which contribute $Q(2Q-1)$. In split coordinates these are the pieces with $S=\emptyset$ and $S=\ZZ/3$, and the two pieces with $S=\ZZ/3$ correspond to $\gamma=0$ and $v=0$ on all sites at once.

\subsection{Numerical values}
For $q=2$ the counts are $176$, $12160$, $17042432$, $50323456$ for $m=1,2,3,4$, all confirmed by direct enumeration (Section~\ref{sec:comp}), with analytic ranks
\[
4.541,\quad 5.215,\quad 3.992,\quad 5.604 .
\]
The value at $m=3$ lies below $\GR(T_3)=5$; the gap is the term $\log_e\kappa(m)$ of Theorem~\ref{thm:periodic}: the nine top components are all defined over $\FF_8$, each contributes about $8^7$ points, and $\log_89\approx1.06$. It is consistent with Remark~\ref{rem:quant}, which gives the weaker lower bound $\GR(T_3)-\log_8 2^6=3$.

\subsection{Slice rank}
By Theorem~\ref{thm:SRTk}, $\SR_{\FF_{q^m}}(T_3)=5$ if $3\mid m$ and $6$ otherwise; so the slice rank, like the analytic rank, drops by one exactly over the fields that split the Frobenius orbits of the top components. The ratio $\SR_{\Fq}(T_3)/\SR_{\Fb}(T_3)=6/5$ is smaller than the ratio $4/3$ attained by $T_k$ for $k$ even, in line with the formula $2k/(2k-\lfloor k/2\rfloor)$.
\section{Slice rank and partition rank of the chains}\label{sec:slice}

\subsection{Definitions}

A trilinear form $t$ over a field $F$ has \emph{slice rank} at most $r$ if it can be written as a sum of $r$ terms of the form $\alpha(x)\beta(y,z)$, $\alpha(y)\beta(x,z)$ or $\alpha(z)\beta(x,y)$, with $\alpha$ linear and $\beta$ bilinear over $F$ \cite[Section~4.1]{BCCGNSU}, \cite{TaoBlog,SawinTao}; we write $\SR_F(t)$. Slice rank was introduced in the symmetric formulation of the cap set bound of Croot, Lev and Pach \cite{CrootLevPach} and Ellenberg and Gijswijt \cite{EllenbergGijswijt}. For $3$-tensors, partition rank \cite{Naslund} coincides with slice rank, because a partition of $\{1,2,3\}$ into two nonempty parts consists of a singleton and a pair. Slice rank can only decrease under extension of the field: $\SR_{F'}(t)\le\SR_F(t)$ for $F'\supseteq F$. We use three known inequalities:
\begin{enumerate}
\item $\AR_E(t)\le\SR_E(t)$ for every finite field $E$ (Lovett \cite[Theorem~1.7(i)]{Lovett}, Kazhdan and Ziegler \cite[Theorem~3.4]{KazhdanZiegler});
\item $\GR(t)\le\SR_F(t)$ for every field $F$ (Kopparty, Moshkovitz and Zuiddam \cite[Theorem~4.1]{KMZ});
\item $\SR_F(t)\le\min(a,b,c)$, using the slices of one coordinate system.
\end{enumerate}

\subsection{The slice rank of \texorpdfstring{$T_k$}{Tk} over every field}

\begin{theorem}\label{thm:SRTk}
For every $q$, $k\ge1$ and $m\ge1$, with $g=\gcd(m,k)$,
\[
\SR_{\Fqm}(T_k)=2k-\frac kg\Big\lfloor\frac g2\Big\rfloor,\qquad \SR_{\Fb}(T_k)=\GR(T_k)=2k-\Big\lfloor\frac k2\Big\rfloor .
\]
In particular $\SR_{\Fq}(T_k)=2k$, and for even $k$, $\SR_{\FF_{q^2}}(T_k)=\SR_{\Fb}(T_k)=3k/2$.
\end{theorem}

\begin{proof}
\emph{The trilinear form.} Identify the output space $K^2$ with its dual through the trace pairing $(w,z)\mapsto\Tr_{K/\Fq}(w_1z_1+w_2z_2)$, which is nondegenerate. Then $T_k$ is the trilinear form
\begin{gather*}
t(x,y,z)=\Tr_{K/\Fq}\big(z_1\lambda v+z_2(\lambda u+\gamma\sigma(v))\big),\\ x=(\lambda,\gamma),\ y=(u,v),\ z=(z_1,z_2)\in K^2 .
\end{gather*}
Over $E=\Fqm$, with $A=K\otimes E\cong L^g$ as in Lemma~\ref{lem:tensorfields}, the base change is $t_E=\Tr_{A/E}(\cdots)=\sum_{j\in\ZZ/g}\Tr_{L/E}\big(z_{1j}\lambda_jv_j+z_{2j}(\lambda_ju_j+\gamma_j\tau(v)_j)\big)$, because the trace of $A=L^g$ over $E$ is the sum of the traces of the factors.

\emph{Upper bound.} Fix an $E$-basis $\omega_1,\dots,\omega_{k/g}$ of $L$. If $\ell(x)$ is an $L$-valued $E$-linear form and $\beta(y,z)$ an $L$-valued $E$-bilinear form, then $\Tr_{L/E}(\ell\beta)=\sum_r\ell^{(r)}(x)\Tr_{L/E}(\omega_r\beta(y,z))$ with $\ell=\sum_r\ell^{(r)}\omega_r$, a sum of $k/g$ slices in the $x$-slot; the same holds in the other slots. Let $S\subseteq\ZZ/g$ be arbitrary. We write $t_E$ as a sum of the following $L$-valued pieces, each costing $k/g$ slices:
\begin{itemize}
\item for $j\in S$: $\Tr\big(\lambda_j(z_{1j}v_j+z_{2j}u_j)\big)$, an $x$-slice in $\lambda_j$;
\item for $j\in S$ with $j+1\in S$: $\Tr\big(z_{2j}\gamma_j\tau(v)_j\big)$, an $x$-slice in $\gamma_j$;
\item for $j\notin S$: $\Tr\big(v_j\cdot(z_{1j}\lambda_j+\epsilon_j)\big)$, a $y$-slice in $v_j$, where $\epsilon_j=z_{2,j-1}\gamma_{j-1}$ if $j-1\in S$ and $j-1\ne g-1$, $\epsilon_j=\rho^{-1}(z_{2,g-1}\gamma_{g-1})$ if $j=0$ and $g-1\in S$, and $\epsilon_j=0$ if $j-1\notin S$;
\item for $j\notin S$: $\Tr\big(z_{2j}(\lambda_ju_j+\gamma_j\tau(v)_j)\big)$, a $z$-slice in $z_{2j}$.
\end{itemize}
The third item absorbs the terms $\Tr(z_{2,j-1}\gamma_{j-1}\tau(v)_{j-1})$ for $j-1\in S$, $j\notin S$; for $j=0$ this uses $\tau(v)_{g-1}=\rho(v_0)$ and $\Tr_{L/E}(w\rho(v))=\Tr_{L/E}(\rho^{-1}(w)v)$, valid because $\rho\in\Gal(L/E)$. Every term of $t_E$ is covered exactly once: the terms $z_{1j}\lambda_jv_j$ and $z_{2j}\lambda_ju_j$ by the first or the third and fourth items, the terms $z_{2j}\gamma_j\tau(v)_j$ by the second item ($j,j+1\in S$), the third item ($j\in S$, $j+1\notin S$) or the fourth item ($j\notin S$). The number of pieces is $|S|+\gr(S)+2(g-|S|)=2g-\runs(S)$, so
\[
\SR_E(T_k)\le\frac kg\min_S\big(2g-\runs(S)\big)=\frac kg\Big(2g-\Big\lfloor\frac g2\Big\rfloor\Big)=2k-\frac kg\Big\lfloor\frac g2\Big\rfloor,
\]
using $\max\runs=\lfloor g/2\rfloor$ for $g\ge2$ and $\runs=0$ for $g=1$.

\emph{Lower bound.} Let $V=2k-\frac kg\lfloor g/2\rfloor$. Choose primes $p$ not dividing $k$ and let $E_p=\FF_{q^{mp}}\supseteq E$; then $\gcd(mp,k)=g$. By Theorem~\ref{thm:Tk}(2), $\AR_{E_p}(T_k)\to V$ as $p\to\infty$, so $\AR_{E_p}(T_k)>V-1$ for some $p$. Then
\[
\SR_E(T_k)\ \ge\ \SR_{E_p}(T_k)\ \ge\ \AR_{E_p}(T_k)\ >\ V-1,
\]
and since slice rank is an integer, $\SR_E(T_k)\ge V$.

\emph{Over $\Fb$.} The upper bound with $g=k$ (over $\FF_{q^{k}}$, hence over $\Fb$) gives $\SR_{\Fb}(T_k)\le2k-\lfloor k/2\rfloor=\GR(T_k)$, and $\GR\le\SR_{\Fb}$ by \cite[Theorem~4.1]{KMZ}.
\end{proof}

\begin{remark}
For $T_2$ the decomposition over $\FF_{q^2}$ is, in the split coordinates of \eqref{eq:T2split} and with $z\in\Fb^4$ dual to the four equations,
\[
t=\lambda_1(z_1v_1+z_3u_1)+v_2(z_2\lambda_2+z_3\gamma_1)+z_4(\lambda_2u_2+\gamma_2v_1),
\]
three slices; over $\FF_{q^m}$ with $m$ odd no decomposition with fewer than four slices exists. The same tensor thus has slice rank $4$ over $\Fq$ and $3$ over $\FF_{q^2}$, with geometric rank $3$.
\end{remark}

\subsection{Consequences for stability constants}

\begin{corollary}\label{cor:SRratio}
For every $q$ and every even $k$,
\[
\frac{\SR_{\Fq}(T_k)}{\SR_{\Fb}(T_k)}=\frac{\SR_{\Fq}(T_k)}{\GR(T_k)}=\frac43 .
\]
Hence any constant $C$ with $\SR_{\Fq}(t)\le C\,\SR_{\Fb}(t)$ for all $3$-tensors over $\Fq$, or with $\SR_{\Fq}(t)\le C\,\GR(t)$ for all $3$-tensors over $\Fq$, satisfies $C\ge4/3$. On the other hand $\SR_F(t)\le\frac32\SR_{\bar F}(t)$ for every $3$-tensor over a perfect field $F$. So the optimal stability constant for slice rank of $3$-tensors over finite fields lies in $[4/3,3/2]$.
\end{corollary}

\begin{proof}
The first part is Theorem~\ref{thm:SRTk}. For the upper bound we use Derksen's $G$-stable rank $\operatorname{rk}_G$ \cite{Derksen}: over a perfect field $F$ one has $\frac2d\SR_F(t)\le\operatorname{rk}_G(t)\le\SR_F(t)$ for $d$-tensors (\cite[Corollary~3.7 and Proposition~4.9]{Derksen}), and $\operatorname{rk}_G$ does not change under base field extension \cite[Theorem~2.5]{Derksen}. With $d=3$, $\tfrac23\SR_F(t)\le\operatorname{rk}_G(t)=\operatorname{rk}_G(t_{\bar F})\le\SR_{\bar F}(t)$.
\end{proof}

The stability results of Chen and Ye \cite[Proposition~5.4]{ChenYe} and \cite[Corollary~7.4]{ChenYePR} assert $\SR_F\le C\,\SR_{\bar F}$ (or $\PR_F\le C'\PR_E$) with constants depending on the order; Cohen and Moshkovitz prove $\SR_F\le3\GR$ over perfect fields, and note that the constant $2$ is possible if the decomposition may be defined over an algebraic extension \cite[Theorem~3.1]{CohenMoshkovitzBilinear}. Corollary~\ref{cor:SRratio} shows that over a finite field and without extension the constant cannot be brought below $4/3$. Thus, for comparisons of $\SR_{\Fq}$ with $\SR_{\Fb}$ or with $\GR$, every constant valid over $\Fq$ itself is at least $4/3$.

\begin{corollary}\label{cor:SRAR}
For $3$-tensors over $\Fq$, the slice rank over $\Fq$ is not determined by the geometric data over $\Fb$: $T_k$ and the direct sum of $3k/2$ copies of the $1\times1\times1$ tensor $xyz$ have the same geometric rank and the same slice rank $3k/2$ over $\Fb$, but slice ranks $2k$ and $3k/2$ over $\Fq$. The analytic ranks over $\Fq$ are $2k-\log_q(3-2q^{-k})$ and $\frac{3k}2\big(1-\log_q(2-q^{-1})\big)$ respectively.
\end{corollary}

\begin{proof}
For $xyz$ the zero set $\{xy=0\}\subseteq\Fq^2$ has $2q-1$ points, so $\AR_{\Fq}(xyz)=2-\log_q(2q-1)=1-\log_q(2-q^{-1})$; slice rank, geometric rank and analytic rank are additive or at least subadditive for direct sums; the slice rank of a direct sum of $r$ copies of $xyz$, a diagonal tensor with nonzero diagonal, is exactly $r$ over every field by Tao's lemma \cite{TaoBlog,SawinTao}.
\end{proof}

\begin{remark}[Partition rank in higher order]
For the order-$d$ tensors $T^{(d)}$ of Section~\ref{sec:higher}, the same argument as in Theorem~\ref{thm:SRTk} gives $\PR_{\Fqm}(T^{(d)})\ge4$ for odd $m$ with $q^m>d$, since $\AR_{\Fqm}(T^{(d)})>3$ there and $\AR\le\PR$ \cite[Theorem~1.7(i)]{Lovett}; and $\PR_{\FF_{q^2}}(T^{(d)})\le3$ from the decomposition of $T_2$ tensored with $w_1\otimes\cdots\otimes w_{d-3}$. So partition rank of order-$d$ tensors over $\Fq$ can exceed partition rank over $\FF_{q^2}$ by the factor $4/3$ in every order $d$, as soon as $q>d$ (and for every $q$ after replacing $\Fq$ by $\FF_{q^m}$ with $m$ odd and $q^m>d$, and $\FF_{q^2}$ by $\FF_{q^{2m}}$).
\end{remark}
\section{The constant \texorpdfstring{$C_3$}{C3}}\label{sec:c3}

For a prime power $q$ let
\[
C_3(q)=\sup\Big\{\frac{\AR_{\Fq}(T)}{\GR(T)}:\ T\ne0\text{ a $3$-tensor over }\Fq\Big\}.
\]
Baily and Lampert proved $\AR_{\Fq}(T)\le(d-1)\GR(T)$ for $d$-tensors over finite fields \cite[Theorem~2.5(2)]{BailyLampert}, so $C_3(q)\le2$. Tanaka proved that the optimal constant for order $d$ is at least $(d-1)/2$ \cite[Corollary~1.3(i)]{Tanaka}, which for $d=3$ gives $C_3(q)\ge1$; the question of comparing $\AR$ and $\GR$ with absolute constants was raised by Chen and Zhao \cite[Section~7.3]{ChenZhao}.

\subsection{The lower bound \texorpdfstring{$4/3$}{4/3}}

\begin{theorem}\label{thm:C3}
For every prime power $q$ and every even $k\ge2$,
\[
\frac{\AR_{\Fq}(T_k)}{\GR(T_k)}=\frac{2k-\log_q(3-2q^{-k})}{3k/2}\ \ge\ \frac43-\frac{2\log_q3}{3k}.
\]
Consequently $4/3\le C_3(q)\le2$ for every $q$.
\end{theorem}

\begin{proof}
Take $m=1$ in Theorem~\ref{thm:Tk}: $\gcd(1,k)=1$, so $\#Z(\Fq)=3q^{2k}-2q^k$ and $\AR_{\Fq}(T_k)=4k-\log_q(3q^{2k}-2q^k)=2k-\log_q(3-2q^{-k})$; and $\GR(T_k)=3k/2$ for even $k$.
\end{proof}

At $q=2$ the ratio is $1.079$ for $k=4$, $1.159$ for $k=6$, $1.228$ for $k=10$ and $1.307$ for $k=40$; at $q=5$ it is $1.111$ for $k=2$ and $1.322$ for $k=40$.

\begin{lemma}[Restriction of scalars]\label{lem:restriction}
Let $T$ be a $3$-tensor over $\FF_{q^k}$ and let $R(T)$ be the same bilinear map viewed over $\Fq$, of format $(ka,kb,kc)$ (the Weil restriction of scalars of $T$, \cite[Section~7.6]{BLR}). Then $\AR_{\Fq}(R(T))=k\,\AR_{\FF_{q^k}}(T)$ and $\GR(R(T))=k\,\GR(T)$. More generally $\AR_{\Fqm}(R(T))=k\,\AR_{\FF_{q^{\mathrm{lcm}(k,m)}}}(T)$. Consequently $C_3(q)\ge C_3(q^k)$.
\end{lemma}

\begin{proof}
$Z_{R(T)}(\Fq)=Z_T(\FF_{q^k})$ as sets, so $\AR_{\Fq}(R(T))=k(a+b)-\log_q\#Z_T(\FF_{q^k})=k\big((a+b)-\log_{q^k}\#Z_T(\FF_{q^k})\big)$. Over $\Fqm$, $Z_{R(T)}(\Fqm)$ is the zero set of $T$ over $\FF_{q^k}\otimes\Fqm\cong L^g$ (Lemma~\ref{lem:tensorfields}), on which $T$ acts factorwise through the $g$ embeddings $\sigma^j$, $0\le j<g$; so $\#Z_{R(T)}(\Fqm)=\prod_j\#Z_{T^{\sigma^j}}(L)=\#Z_T(L)^g$, since $T^{\sigma^j}$ (coefficients conjugated by $\sigma^j$) has the same number of zeros over $L$ as $T$. With $|L|=q^{\ell}$, $\ell=\mathrm{lcm}(k,m)$, and $g\ell/m=k$ this gives the formula. Over $\Fb$, Lemma~\ref{lem:splitFbar} decomposes $R(T)$ into the direct sum of the $k$ conjugates $T^{\sigma^j}$, each of geometric rank $\GR(T)$.
\end{proof}

\subsection{Gated chains do not bootstrap}

The ratio $4/3$ comes from the competition between two strata in the split model: the alternating set $S$, of value $k(n+1)/2$, and the translation-invariant strata that are the only ones visible over $\Fq$. The next theorem shows that, within the class of gated chains, this is the only gain.

\begin{theorem}\label{thm:barrier}
For every bilinear $\Gamma$ with $\GR(\Gamma)\ge1$ and every $k\ge1$,
\[
\AR_{\Fq}(T_{\Gamma,k})\ \le\ \max\Big\{\frac43,\ \frac{\AR_{\FF_{q^k}}(\Gamma)}{\GR(\Gamma)}\Big\}\cdot\GR(T_{\Gamma,k}).
\]
If $\Gamma=0$ then $\AR_{\Fq}(T_{\Gamma,k})\le\GR(T_{\Gamma,k})$. In particular gated chains give $\AR_{\Fq}/\GR\le\max\{4/3,C_3(q^k)\}\le\max\{4/3,C_3(q)\}$.
\end{theorem}

\begin{proof}
Let $h=\GR(\Gamma)$, $n=N_u+N_v$ and $\alpha=\AR_{\FF_{q^k}}(\Gamma)=c_x+N_v-\log_{q^k}z_\Gamma(\FF_{q^k})$. By Theorem~\ref{thm:chaincount} with $m=1$ (so $g=1$, $L=K$, $Q=q^k$),
\[
\#Z(\Fq)=(Q-1)Q^{c_x}+Q^{N_u}z_\Gamma(K)\ \ge\ \max\big\{Q^{N_u}z_\Gamma(K),\ Q^{c_x}\big\}.
\]
The first bound gives $\AR_{\Fq}(T_{\Gamma,k})\le k(1+c_x+n)-k\big(N_u+c_x+N_v-\alpha\big)=k(1+\alpha)$. Also $\AR_{\Fq}(T_{\Gamma,k})\le kn$, the dimension of the $y$-slot (Lemma~\ref{lem:ARbasic}(1)). Moreover $\alpha\le\min(N_u,N_v)\le n/2$ by Lemma~\ref{lem:ARbasic}(1) applied to $\Gamma$. On the other side, Corollary~\ref{cor:chainGRbounds} gives $\GR(T_{\Gamma,k})\ge k\min\{(n+1)/2,1+h\}$. So
\[
\frac{\AR_{\Fq}(T_{\Gamma,k})}{\GR(T_{\Gamma,k})}\ \le\ \frac{\min\{n,\,1+\alpha\}}{\min\{(n+1)/2,\,1+h\}} .
\]
If the minimum in the denominator is $(n+1)/2$, the ratio is at most $(1+n/2)/((n+1)/2)=(n+2)/(n+1)\le4/3$ for $n\ge2$; and $n\ge2$ since $N_u,N_v\ge1$. If the minimum is $1+h$, the ratio is at most $(1+\alpha)/(1+h)\le\max\{1,\alpha/h\}$ when $h\ge1$. If $h=0$, then $\Gamma=0$, $\alpha=0$, and the ratio is at most $1/\min\{(n+1)/2,1\}=1$. The last statement follows from Lemma~\ref{lem:restriction}.
\end{proof}

\begin{remark}\label{rem:equality}
Equality $4/3$ in the limit $k\to\infty$ requires $n=2$, that is $N_u=N_v=1$, $\alpha$ close to $1=n/2$, and $1+h\ge3/2$; this is exactly the situation of $T_k$, where $\Gamma$ is multiplication of scalars. The analysis shows what a construction beating $4/3$ must avoid: the absorbing variables $u$ must be at least as numerous as the coupling constraints, which caps the coupling cost of the fully gated stratum at half the $y$-dimension per site. Tanaka's hypergraph construction \cite{Tanaka} avoids this cap in order $d\ge4$ by coupling $s$ sites at once; in order three, K\H{o}nig's theorem \cite{Konig,LovaszPlummer} makes the monomial version of that idea useless, as Corollary~\ref{cor:monomial} below shows.
\end{remark}

\begin{remark}\label{rem:C3fixedq}
Theorem~\ref{thm:C3} gives the same lower bound $4/3$ for every $q$, including $q=2$, while Remark~\ref{rem:T2ratio} shows that for fixed $k$ the ratio improves with $q$. Lemma~\ref{lem:restriction} shows that $C_3(q)$ is non-increasing along $q\mapsto q^k$; whether $C_3(q)$ depends on $q$ at all is open (Section~\ref{sec:open}).
\end{remark}
\section{Small geometric rank and small formats}\label{sec:small}

In this section we show that Theorem~\ref{thm:T2} is optimal: oscillation needs geometric rank at least $3$ and all sides at least $4$.

\subsection{Spaces of matrices of rank one}

\begin{lemma}\label{lem:rank1}
Let $\mathcal L$ be a linear space of $c\times b$ matrices over an algebraically closed field such that every element has rank at most $1$ and $\dim\mathcal L\ge2$. Then either all elements of $\mathcal L$ have the same column space $\langle w\rangle$ (so $\mathcal L=w\otimes W$ for a space $W$ of row vectors), or all have the same row space. Exactly one of the two alternatives holds.
\end{lemma}

\begin{proof}
This is classical; see Eisenbud and Harris \cite[Section~1]{EisenbudHarris} and Atkinson and Lloyd \cite{AtkinsonLloyd}. For completeness: let $A=w_1\otimes r_1$ and $A'=w_2\otimes r_2$ be linearly independent elements. If $w_1,w_2$ are independent and $r_1,r_2$ are independent, then $A+A'$ has rank $2$. So $w_1\parallel w_2$ or $r_1\parallel r_2$. Suppose $w_1\parallel w_2$ but $r_1\not\parallel r_2$, and let $A''=w_3\otimes r_3\in\mathcal L$. If $w_3\not\parallel w_1$, then $r_3\parallel r_1$ and $r_3\parallel r_2$ (apply the dichotomy to the pairs $(A,A'')$ and $(A',A'')$), a contradiction. So all column spaces equal $\langle w_1\rangle$. Both alternatives at once would force $\dim\mathcal L\le1$.
\end{proof}

\subsection{Geometric rank at most two}

\begin{theorem}\label{thm:gr2}
If $\GR(T)\le2$, then $T$ has a top component defined over $\Fq$; hence $\AR_{\Fqm}(T)\to\GR(T)$.
\end{theorem}

\begin{proof}
Let $R=\nu(\A^a)$ be the generic rank of $M$. Suppose that no top component is rational, and let $C=K(Y)$ be any top component (Theorem~\ref{thm:strat}), so that $\codim Y+r(Y)=\GR(T)\le2$ and $\Frob(Y)\ne Y$. We go through the possible values of $(\codim Y,r(Y))$.

\emph{$\codim Y=0$.} Then $Y=\A^a$, which is defined over $\Fq$; contradiction.

\emph{$r(Y)=0$.} Then $Y\subseteq\ker M=\{x:M(x)=0\}$, a linear subspace defined over $\Fq$, and $\nu(\ker M)=\codim\ker M\le\codim Y=\GR(T)$. So $\ker M$ is a minimiser and $K(\ker M)$ is a rational top component; contradiction.

\emph{$\codim Y=1$, $r(Y)=1$, $\GR(T)=2$.} If $R\le2$, then $\A^a$ is a minimiser and $K(\A^a)$ is rational, a contradiction; so $R\ge3$. Write $Y=V(h)$ with $h$ irreducible. All $2\times2$ minors of $M$ vanish on $Y$. Since $R\ge2$, some $2\times2$ minor $\mu$ is a nonzero quadratic form. As $\mu$ has coefficients in $\Fq$, it vanishes also on $\Frob(Y)=V(h^{\Frob})$, where $h^{\Frob}$ is $h$ with Frobenius applied to its coefficients. Since $\Frob(Y)\ne Y$, the irreducible polynomials $h$ and $h^{\Frob}$ are not associate, so $hh^{\Frob}\mid\mu$ and $2\deg h\le2$. Hence $h$ is linear, and homogeneous because it divides a homogeneous polynomial; so $Y$ and $\Frob(Y)$ are distinct hyperplanes through $0$, and $Y+\Frob(Y)=\A^a$.

The image $\mathcal L=M(Y)$ is a linear space of matrices of rank $\le1$. If $\dim\mathcal L\le1$, then $M(\A^a)=M(Y)+M(\Frob Y)=\mathcal L+\mathcal L^{\Frob}$ is spanned by at most two matrices of rank $\le1$, so $R\le2$; contradiction. So $\dim\mathcal L\ge2$, and by Lemma~\ref{lem:rank1} either all matrices in $\mathcal L$ have column space $\langle w\rangle$, or all have the same row space. In the first case, all matrices in $\mathcal L^{\Frob}=M(\Frob Y)$ have column space $\langle w^{\Frob}\rangle$, and every matrix in $M(\A^a)=\mathcal L+\mathcal L^\Frob$ has column space inside $\langle w,w^\Frob\rangle$, so $R\le2$; contradiction. The second case is symmetric (row spaces).

Since $\codim Y+r(Y)\le2$, these cases are exhaustive. The convergence follows from Theorem~\ref{thm:dichotomy}(1).
\end{proof}

\subsection{Small sides}

\begin{theorem}\label{thm:sides}
If $\min(a,b,c)\le3$, then $T$ has a top component defined over $\Fq$ (for every choice of input slots), and $\AR_{\Fqm}(T)\to\GR(T)$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:bias} and Corollary~\ref{cor:slotindep} we may choose the slots so that the side of dimension $\le3$ is the $x$-slot, $a\le3$. The stratum $Y=\{0\}$ has value $a$, so $\GR(T)\le a\le3$. If $\GR(T)=a$, then $\{0\}\times\A^b=K(\{0\})$ is a rational top component. Otherwise $\GR(T)\le2$ and Theorem~\ref{thm:gr2} applies.
\end{proof}

\begin{corollary}\label{cor:444}
Let $T$ be a $3$-tensor over $\Fq$ whose analytic rank does not converge. Then
\[
3\le\GR(T)\le\min(a,b,c)-1,\qquad\text{in particular } a,b,c\ge4 .
\]
If $T$ has format $4\times4\times4$, then $\GR(T)=3$ and the set of limit points of $\AR_{\Fqm}(T)$ is exactly $\{3,4\}$. The tensor $T_2$ shows that oscillating tensors of format $4\times4\times4$ exist over every finite field.
\end{corollary}

\begin{proof}
$\GR\ge3$ is Theorem~\ref{thm:gr2}. If $\GR(T)=\min(a,b,c)$, then (choosing the smallest side as the $x$-slot) $\{0\}\times\A^b$ is a rational top component, so $T$ converges. For format $4\times4\times4$ this leaves $\GR=3$; by Theorem~\ref{thm:dichotomy}(3) the limit points are integers in $[3,4]$, the value $3$ occurs, and $4$ occurs because $T$ does not converge.
\end{proof}

\begin{corollary}\label{cor:pencils}
Every matrix pencil (a $2\times b\times c$ tensor) and every $3\times b\times c$ tensor over $\Fq$ has convergent analytic rank. This does not need Kronecker's classification of pencils \cite[Chapter~XII]{Gantmacher}.
\end{corollary}

\begin{remark}\label{rem:smallconverse}
The proofs give more: if $\GR(T)\le2$ or $\min(a,b,c)\le3$, there is a rational top component of one of the forms $K(\A^a)$, $K(\ker M)$, $K(Y)$ with $Y$ an $\Fq$-rational linear subspace (for instance a rational hyperplane), or $\{0\}\times\A^b$, for a suitable choice of slots. So for such tensors $\AR_{\Fqm}(T)\le\GR(T)+O(q^{-m/2})$ holds with an explicit linear or determinantal component; when that component is a product of linear spaces (for instance in the second and fourth cases), Theorem~\ref{thm:product} gives the exact inequality $\AR_{\Fqm}(T)\le\GR(T)$ for every $m$.
\end{remark}

\begin{remark}\label{rem:TanakaSize}
Tanaka's smallest oscillating example has order $4$ and inputs of dimension $L^2=225$ ($s=3$, $n=5$) \cite{Tanaka}. Corollary~\ref{cor:444} shows that in order three the minimal oscillating format is $4\times4\times4$, and Section~\ref{sec:higher} gives order-$d$ examples with all inputs of dimension $4$.
\end{remark}

\subsection{The shape of the smallest oscillators}

\begin{proposition}\label{prop:shape4}
Let $T$ be a $3$-tensor over $\Fq$ whose analytic rank does not converge and whose $x$-slot has dimension $a=4$. Then $\GR(T)=3$, the generic rank $R$ of $M$ is at least $4$, and every top component $K(Y)$ is of one of the following two kinds:
\begin{enumerate}
\item $Y$ is a hyperplane through $0$, $r(Y)=2$, and the Frobenius orbit of $Y$ has length $2$ or $3$;
\item $\codim Y=2$ and $r(Y)=1$.
\end{enumerate}
For $T_2$ both top components are of the first kind, with orbit length $2$.
\end{proposition}

\begin{proof}
$\GR(T)=3$ by Corollary~\ref{cor:444}. If $R\le3$ then $\nu(\A^4)=R\le\GR$ and $K(\A^4)$ would be a rational top component; so $R\ge4$. Let $K(Y)$ be a top component, so $\codim Y+r(Y)=3$ and $Y$ is not defined over $\Fq$ (otherwise $T$ would converge; Theorem~\ref{thm:strat}(4) and Theorem~\ref{thm:dichotomy}). The case $\codim Y=0$ is excluded because $\A^4$ is rational, and the case $r(Y)=0$ is excluded as in the proof of Theorem~\ref{thm:gr2} ($\ker M$ would be a rational minimiser). If $\codim Y=1$ and $r(Y)=2$, write $Y=V(h)$. All $3\times3$ minors of $M$ vanish on $Y$ and on its conjugates $\Frob^i(Y)$, and some $3\times3$ minor $\mu$ is a nonzero cubic form because $R\ge3$. If the orbit of $Y$ has length $\ell\ge2$, the pairwise non-associate irreducible polynomials $h^{\Frob^i}$, $0\le i<\ell$, all divide $\mu$, so $\ell\deg h\le3$. Hence $\deg h=1$ and $\ell\in\{2,3\}$, and $h$ is homogeneous because it divides a form. The remaining case is $\codim Y=2$, $r(Y)=1$.
\end{proof}

We do not know whether the second kind, or an orbit of length $3$ in the first kind, occurs in format $4\times4\times4$; by Theorem~\ref{thm:dichotomy} an orbit of length $3$ would give an oscillating tensor whose analytic rank converges to $\GR$ exactly along $3\mid m$.
\section{Product components and the lattice of shrunk subspaces}\label{sec:product}

\subsection{The lattice}

For a subspace $W\subseteq\Fb^b$ let
\[
U_W=\{x\in\Fb^a:\ B(x,w)=0\ \text{for all }w\in W\},\qquad f(W)=\dim U_W+\dim W .
\]
Then $U_W\times W\subseteq Z$ is a linear subspace of dimension $f(W)$.

\begin{theorem}\label{thm:product}
Suppose that for some choice of input slots some top component of $T$ is a product $U\times W$ of linear subspaces. Then there is a linear subspace $U^*\times W^*\subseteq Z$ of dimension $\dim Z$ that is defined over $\Fq$. Consequently
\[
\#Z(\Fqm)\ge q^{m(a+b-\GR(T))}\quad\text{and}\quad\AR_{\Fqm}(T)\le\GR(T)\qquad\text{for every }m\ge1,
\]
and $\AR_{\Fqm}(T)\to\GR(T)$.
\end{theorem}

\begin{proof}
By slot symmetry of $\AR$ and $\GR$ (Lemma~\ref{lem:bias} and \cite[Theorem~3.2]{KMZ}) we may assume the product component lies in $Z=Z_{xy}$. For $w\in\Fb^b$ and $\zeta\in\Fb^c$ let $\ell_{w,\zeta}$ be the linear form $x\mapsto\langle B(x,w),\zeta\rangle$, and for a subspace $W$ let $\Lambda(W)=\spn\{\ell_{w,\zeta}:w\in W,\zeta\in\Fb^c\}\subseteq(\Fb^a)^*$ and $\rho(W)=\dim\Lambda(W)$. Then $U_W$ is the common zero set of $\Lambda(W)$, so $\dim U_W=a-\rho(W)$ and $f(W)=a+\dim W-\rho(W)$.

$\Lambda$ is additive on sums, $\Lambda(W_1+W_2)=\Lambda(W_1)+\Lambda(W_2)$, and monotone, so $\Lambda(W_1\cap W_2)\subseteq\Lambda(W_1)\cap\Lambda(W_2)$. Hence
\[
\rho(W_1+W_2)+\rho(W_1\cap W_2)\le\rho(W_1)+\rho(W_2),
\]
and, $\dim$ being modular, $f(W_1+W_2)+f(W_1\cap W_2)\ge f(W_1)+f(W_2)$. If $W_1,W_2$ both maximise $f$, both terms on the left are at most $\max f$, so both are maximisers. Therefore the sum $W^*$ of all maximisers is a maximiser, the largest one.

Since $B$ has coefficients in $\Fq$, $f(\Frob(W))=f(W)$ for every subspace ($\Frob$ maps $U_W$ onto $U_{\Frob W}$ and preserves dimensions of subspaces). So $\Frob(W^*)$ is a maximiser, hence $\Frob(W^*)\subseteq W^*$ and equality holds by dimension. A $\Frob$-stable subspace is defined over $\Fq$ (Lemma~\ref{lem:descent}), and then so is $U^*=U_{W^*}$.

Finally, every linear subspace $U\times W\subseteq Z$ satisfies $U\subseteq U_W$, so $\dim(U\times W)\le f(W)\le\dim Z$. If $U\times W$ is a component of dimension $\dim Z$, then $f(W)=\dim Z$, so $\max f=\dim Z$ and $U^*\times W^*$ has dimension $\dim Z$. Its $\Fqm$-points form an $\Fqm$-vector space of dimension $\dim Z$, which gives the bound on $\#Z(\Fqm)$, and Lemma~\ref{lem:bias} gives $\AR_{\Fqm}(T)\le\GR(T)$. Convergence follows from Theorem~\ref{thm:dichotomy}(1).
\end{proof}

The argument is the one that shows that maximal ``shrunk'' subspaces of a space of matrices form a lattice and that the non-commutative rank is attained on a subspace defined over the ground field \cite{FortinReutenauer,IQS,Lovasz}; here the space of matrices is $\{M(x)\}$ acting on $y$, or rather the space of $y$-slices.

\begin{remark}[Two-slot slice rank]\label{rem:twoslot}
The quantity $a+b-\max_Wf(W)$ is the least $r$ such that $T$ can be written with $r$ slices in the $x$- and $y$-slots only: if $T$ vanishes on $U\times W\times\Fb^c$, choose $\codim U$ linear forms cutting out $U$ and $\codim W$ forms cutting out $W$; in adapted coordinates every monomial of $t$ contains one of these forms. Conversely $r$ such slices vanish on the common zero set of their linear forms. So Theorem~\ref{thm:product} says: if $\GR(T)$ equals one of the three two-slot slice ranks of $T$ over $\Fb$, then $\AR_{\Fqm}(T)\le\GR(T)$ for every $m$. (Always $\GR\le\SR\le$ each two-slot slice rank \cite[Theorem~4.1]{KMZ}; a linear subspace of $Z$ of dimension $\dim Z$ is a top component.) For $T_2$ the three two-slot slice ranks over $\Fb$ are therefore all at least $4$, since equality with $\GR(T_2)=3$ would force convergence, while $\SR_{\Fb}(T_2)=3$: the optimal decomposition uses all three slots.
\end{remark}

\subsection{Monomial tensors}

\begin{corollary}\label{cor:monomial}
Let $\Omega$ be a bipartite graph on $[b]\sqcup[c]$ and $T=\sum_{(i,j)\in\Omega}x_{ij}y_iz_j$, each variable $x_{ij}$ occurring in exactly one monomial. Suppose $T$ is monomial in this sense over $\Fb$ after a change of coordinates, not necessarily defined over $\Fq$. Then $\GR(T)=\operatorname{mat}(\Omega)$, the matching number, and $\AR_{\Fqm}(T)\le\GR(T)$ for every $m$.
\end{corollary}

\begin{proof}
Use $(y,z)$ as input slots. $Z_{yz}=\{(y,z):y_iz_j=0\ \forall(i,j)\in\Omega\}$ is the union over vertex covers $I\sqcup J$ of $\Omega$ of the coordinate subspaces $\{y_I=0,z_J=0\}$. So every component is a product of linear subspaces, and the codimension of $Z_{yz}$ is the minimum size of a vertex cover, which equals $\operatorname{mat}(\Omega)$ by K\H{o}nig's theorem \cite{Konig,LovaszPlummer}. The hypotheses of Theorem~\ref{thm:product} are geometric, so they hold for $T$ over $\Fq$ as soon as they hold after a change of coordinates over $\Fb$.
\end{proof}

When the change of coordinates is defined over $\Fq$ the conclusion is elementary; when it is not, Frobenius acts on the coordinates by a permutation that preserves $\Omega$, and Theorem~\ref{thm:product} recovers the fact that the minimum vertex covers of a bipartite graph form a lattice whose top element (the cover using as many vertices of the second side as possible) is invariant under every automorphism of the graph preserving the two sides.

\subsection{Anatomy of the counterexample}

\begin{proposition}\label{prop:anatomy}
For the tensor $T_2$ of Theorem~\ref{thm:T2}:
\begin{enumerate}
\item The top components lie over the hyperplanes $H_1,H_2$ of $x$-space; so linearity of the minimising strata does not imply convergence, and Theorem~\ref{thm:product} needs products, not linear bases.
\item In split coordinates, the entries of $M(x)$ are $\lambda_1,\lambda_1,\lambda_2,\lambda_2,\gamma_1,\gamma_2$ at six distinct positions. Giving the two occurrences of each $\lambda_i$ separate names produces a tensor that is monomial over $\Fb$, hence convergent by Corollary~\ref{cor:monomial}.
\item There is no rule $\sqcup$ assigning to each pair of top components a top component with $C\sqcup C'=C'\sqcup C$ and $\Frob(C\sqcup C')=\Frob(C)\sqcup\Frob(C')$.
\item The natural join $J=\overline{\{(x_1+x_2,y):x_i\in H_i,\ y\in\ker M(x_1)\cap\ker M(x_2)\}}$ is $\A^4\times\{0\}$, of dimension $4$, and the meet $K(H_1\cap H_2)$ has dimension $4$; so $\dim J+\dim K(H_1\cap H_2)=8<10=\dim C_1+\dim C_2$. The supermodular inequality behind Theorem~\ref{thm:product} fails for the top components of $T_2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) and (2) are read off \eqref{eq:T2split}. (3) Otherwise $C_1\sqcup C_2$ would be $\Frob$-stable, since $\Frob$ swaps $C_1$ and $C_2$, contradicting Theorem~\ref{thm:T2}(3). (4) For generic $x_1\in H_1$, $\ker M(x_1)=\{v_2=0,\ \lambda_2u_2+\gamma_2v_1=0\}$, and for generic $x_2\in H_2$, $\ker M(x_2)=\{v_1=0,\ \lambda_1'u_1+\gamma_1'v_2=0\}$; their intersection is $\{v=0,u=0\}$. The set $H_1\cap H_2=\{\lambda=0\}$ has codimension $2$ and generic rank $2$, so its kernel bundle has dimension $4+4-2-2=4$.
\end{proof}
\section{All \texorpdfstring{$2\times2\times n$}{2x2xn} tensors}\label{sec:types}

By Theorem~\ref{thm:sides}, tensors with a side of dimension $2$ always converge. Here we compute their analytic rank exactly over every extension, for every $q$.

\subsection{Classification}

A $2\times2\times n$ tensor over $\Fq$ is a list of $n$ matrices $M_1,\dots,M_n\in M_2(\Fq)$ (its slices in the third slot). Let $R=\spn(M_1,\dots,M_n)\subseteq M_2(\Fq)$ and $d=\dim R$. Changing coordinates in the third slot does not change $R$, and changing coordinates in the first two slots replaces $R$ by $PRQ$ with $P,Q\in\GL_2(\Fq)$. Conversely two tensors with the same $n$ whose spaces are equivalent under $R\mapsto PRQ$ are equivalent (choose a basis of the third slot adapted to the kernel of $x\mapsto\sum x_tM_t$). So the equivalence classes of $2\times2\times n$ tensors correspond to the orbits of $\GL_2(\Fq)\times\GL_2(\Fq)$ on subspaces of $M_2(\Fq)$ of dimension $d\le n$.

\begin{theorem}\label{thm:classify}
For every prime power $q$, the subspaces of $M_2(\Fq)$ fall into exactly eleven orbits under $R\mapsto PRQ$, with the following representatives ($E_{ij}$ are matrix units, $N=E_{12}$, and $C$ is any matrix with irreducible characteristic polynomial):
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
$d$ & name & representative & description\\
\midrule
0 & $0$ & $0$ & \\
1 & R1 & $\langle E_{11}\rangle$ & a rank-one matrix\\
1 & B3 & $\langle I\rangle$ & an invertible matrix\\
2 & B1 & $\langle E_{11},E_{12}\rangle$ & rank $\le1$, common column space\\
2 & B2 & $\langle E_{11},E_{21}\rangle$ & rank $\le1$, common row space\\
2 & G & $\langle E_{11},E_{22}\rangle$ & diagonal\\
2 & W & $\langle I,N\rangle$ & a non-semisimple pencil\\
2 & A & $\langle I,C\rangle\cong\FF_{q^2}$ & a field\\
3 & H1 & $\{X_{11}=0\}$ & dual of R1\\
3 & H2 & $\{\tr X=0\}$ & dual of B3\\
4 & F & $M_2(\Fq)$ & \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
\emph{Dimensions $0,1,4$.} Clear: a single nonzero matrix is equivalent to $E_{11}$ or $I$ according to its rank.

\emph{Dimension $3$.} The pairing $\langle X,Y\rangle=\tr(XY^{\mathsf T})$ is nondegenerate and $\langle PXQ,Y\rangle=\langle X,P^{\mathsf T}YQ^{\mathsf T}\rangle$, so $R\mapsto R^\perp$ maps the orbit of $R$ onto the orbit of $R^\perp$. The orthogonal complements of $\langle E_{11}\rangle$ and $\langle I\rangle$ are $\{X_{11}=0\}$ and $\{\tr X=0\}$. So there are two orbits of dimension $3$.

\emph{Dimension $2$, no invertible element.} The determinant restricted to $R$ is a binary quadratic form vanishing on all of $R$. A binary quadratic form $\alpha s^2+\beta st+\gamma t^2$ vanishing at $(1,0)$, $(0,1)$ and $(1,1)$ is zero. So every element of $R\otimes\Fb$ has rank $\le1$, and by Lemma~\ref{lem:rank1} (whose proof works over any field) $R$ has a common column space or a common row space; then $R=w\otimes\Fq^2$ or $\Fq^2\otimes r$, equivalent to B1 or B2. These two are not equivalent, since $R\mapsto PRQ$ preserves the property of having a common column space.

\emph{Dimension $2$, with an invertible element $P_0$.} Replacing $R$ by $P_0^{-1}R$ we may assume $I\in R$, so $R=\langle I,X\rangle$ with $X\notin\Fq I$; conjugation $X\mapsto PXP^{-1}$ preserves $I$, and $X$ may be replaced by $\alpha X+\beta I$ with $\alpha\ne0$. If the characteristic polynomial of $X$ has two distinct roots in $\Fq$, $X$ is conjugate to a diagonal matrix and $R=\langle E_{11},E_{22}\rangle$. If it has a double root $\beta$, then $X-\beta I$ is a nonzero nilpotent, conjugate to $N$. If it is irreducible, $R=\Fq[X]$ is a subfield isomorphic to $\FF_{q^2}$; any two embeddings of $\FF_{q^2}$ into $M_2(\Fq)$ are conjugate, because they make $\Fq^2$ into a one-dimensional $\FF_{q^2}$-vector space and an $\FF_{q^2}$-basis vector for each gives the conjugating matrix. The three types G, W, A are distinguished by the number of rank-one elements ($2(q-1)$, $q-1$, $0$; see below), and they are distinguished from B1, B2 by having an invertible element.
\end{proof}

For $q=2$ the eleven orbits were also obtained by direct enumeration of the $67$ subspaces of $M_2(\FF_2)$ (Section~\ref{sec:comp}). The name ``A'' is chosen because over $\FF_2$, $\langle I,C\rangle$ with $C=\begin{pmatrix}0&1\\1&1\end{pmatrix}$ is the multiplication tensor of $\FF_4$, which appeared in Example~\ref{ex:fieldmult}.

\subsection{Exact analytic rank}

\begin{theorem}\label{thm:types}
Let $T$ be a $2\times2\times n$ tensor over $\Fq$ of type $R$ with $d=\dim R$, and let $e=q^m$. Then
\begin{gather*}
\#Z(\Fqm)=e^{n-d}\,\Sigma_R(e),\qquad \AR_{\Fqm}(T)=d+2-\log_e\Sigma_R(e),\\ \Sigma_R(e)=e^2+N_1e+N_2,
\end{gather*}
where $N_1,N_2$ are the numbers of elements of rank $1$ and $2$ in $R\otimes\Fqm$. The values are:
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
type & $\Sigma_R(e)$ & $\AR_{\Fqm}(T)$ & $\lim=\GR$\\
\midrule
$0$ & $e^2$ & $0$ & $0$\\
R1 & $2e^2-e$ & $1-\log_e(2-e^{-1})$ & $1$\\
B3 & $e^2+e-1$ & $3-\log_e(e^2+e-1)$ & $1$\\
B1, B2 & $e^3+e^2-e$ & $3-\log_e(e^2+e-1)$ & $1$\\
G & $(2e-1)^2$ & $4-2\log_e(2e-1)$ & $2$\\
W & $3e^2-2e$ & $3-\log_e(3e-2)$ & $2$\\
A, $m$ even & $(2e-1)^2$ & $4-2\log_e(2e-1)$ & $2$\\
A, $m$ odd & $2e^2-1$ & $2-\log_e(2-e^{-2})$ & $2$\\
H1 & $3e^3-2e^2$ & $3-\log_e(3e-2)$ & $2$\\
H2 & $2e^3-e$ & $2-\log_e(2-e^{-2})$ & $2$\\
F & $2e^4-e^2$ & $2-\log_e(2-e^{-2})$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
Use the third slot as the $x$-slot: $M(x)=\sum_tx_tM_t$ runs over $R\otimes\Fqm$, each value taken $e^{n-d}$ times, and the kernel of a $2\times2$ matrix $X$ has $e^{2-\operatorname{rank}X}$ elements; so \eqref{eq:countrank} gives the first formula, and $\AR=(n+2)-(n-d)-\log_e\Sigma_R$. In each case $N_2=e^d-1-N_1$, and $N_1$ is counted as follows.
\begin{itemize}
\item R1: every nonzero element has rank $1$: $N_1=e-1$.
\item B3: every nonzero element is invertible: $N_1=0$.
\item B1, B2: every nonzero element has rank $1$: $N_1=e^2-1$.
\item G: $\operatorname{diag}(s,t)$ has rank $1$ iff exactly one of $s,t$ is $0$: $N_1=2(e-1)$.
\item W: $sI+tN$ has determinant $s^2$: rank $1$ iff $s=0\ne t$: $N_1=e-1$.
\item A: $R\otimes\Fqm\cong\FF_{q^2}\otimes\Fqm$ is a field if $m$ is odd, so $N_1=0$; if $m$ is even it is $\Fqm\times\Fqm$ embedded in $M_2(\Fqm)$ as a conjugate of the diagonal matrices, so $N_1=2(e-1)$ (Lemma~\ref{lem:tensorfields}).
\item H1: $\begin{pmatrix}0&s\\t&u\end{pmatrix}$ has determinant $-st$; the nonzero triples with $st=0$ number $(2e-1)e-1$.
\item H2: $\begin{pmatrix}s&t\\u&-s\end{pmatrix}$ has determinant $-(s^2+tu)$. The nonzero solutions of $s^2+tu=0$ form the affine cone over a smooth conic, which has $e+1$ points over $\Fqm$, so $N_1=(e+1)(e-1)=e^2-1$. (In characteristic $2$ one can also argue that for each $(t,u)$ there is exactly one $s$ with $s^2=tu$.)
\item F: $N_1=(e^2-1)(e+1)$, the number of rank-one $2\times2$ matrices over $\Fqm$.
\end{itemize}
Substituting gives the table. Each limit equals $\GR(T)$, as Theorem~\ref{thm:sides} predicts, and $\GR$ is read off from the leading term.
\end{proof}

\begin{remark}\label{rem:typesremarks}
Several types are indistinguishable by analytic rank at every $m$: B3 and B1 (and B2), W and H1, H2 and F; type A agrees with G for even $m$ and with H2 and F for odd $m$. Type A is the only type whose analytic rank depends on the parity of $m$, yet it converges. Take a $2$-dimensional slot as the $x$-slot and the $n$-slot as the $y$-slot (with $n\ge2$). Over $\Fb$ the slices become diagonal, $M(x)$ is equivalent to $s\mapsto(x_1s_1,x_2s_2)$, and there are four top components, all of codimension $2$: the kernel bundles over $\A^2$ and over $\{0\}$, which are rational, and those over the two coordinate lines, which are conjugate over $\FF_{q^2}$ and swapped by Frobenius. So $\kappa(m)=2$ for odd $m$ and $\kappa(m)=4$ for even $m$, matching the leading coefficients $2$ and $4$ of $\Sigma_R$. This is the smallest instance of the phenomenon of Theorem~\ref{thm:periodic} in which $\kappa(m)$, but not $\delta(m)$, depends on $m$.
\end{remark}

\begin{remark}
Theorem~\ref{thm:types} also gives the bias of every $2\times2\times n$ tensor over $\Fqm$ explicitly: $\bias=e^{-d-2}\Sigma_R(e)$. For example, the multiplication tensor of $\FF_{q^2}$ over $\Fq$ (type A at $m=1$) has bias $(2q^2-1)/q^4$.
\end{remark}
\section{Varying the prime: integral tensors}\label{sec:primes}

Kopparty, Moshkovitz and Zuiddam proved that for every tensor $T$ with integer coefficients,
\[
\liminf_{p\to\infty}\AR_{\FF_p}(T\bmod p)=\GR(T),
\]
the $\liminf$ over primes and $\GR$ computed over $\CC$ \cite[Theorem~8.1]{KMZ}; Chen and Ye restate this as their equation~(18) and remark that Theorem~4.3 and~(18) both say that geometric rank is the limit of analytic ranks under base change \cite{ChenYe}. The construction of Section~\ref{sec:chains} shows that, already for $3$-tensors, the $\liminf$ over primes cannot be replaced by a limit; the oscillation is now governed by the splitting of $p$ in a number field.

\subsection{Gated chains over rings of integers}

Let $F$ be a number field that is a cyclic extension of $\QQ$ of degree $k$, with Galois group generated by $\sigma$, and let $\cO_F$ be its ring of integers, a free $\ZZ$-module of rank $k$. For a bilinear map $\Gamma$ with integer coefficients define $T^F_{\Gamma}$ on $\cO_F\times\cO_F^{c_x}$ and $\cO_F^{N_u}\times\cO_F^{N_v}$ by the formula of Definition~\ref{def:chain}:
\[
B\big((\lambda,\gamma),(u,v)\big)=\big(\lambda v,\ \lambda u+\Gamma(\gamma,\sigma(v))\big).
\]
Choosing a $\ZZ$-basis of $\cO_F$ makes this a tensor with integer coefficients; for a prime $p$ its reduction $T^F_\Gamma\bmod p$ is the same formula on $\cO_F/p\cO_F$.

\begin{theorem}\label{thm:primes}
Let $p$ be a prime unramified in $F$, let $f$ be the order of its Frobenius element in $\Gal(F/\QQ)$ (the residue degree), $g=k/f$, and $Q=p^f$. Then
\[
\#Z_{T^F_\Gamma}(\FF_p)=\sum_{S\subseteq\ZZ/g}(Q-1)^{g-|S|}\,Q^{\,c_x(g-|S|)+N_u|S|+(c_x+N_v)\runs(S)}\ z_\Gamma(\FF_{Q})^{\gr(S)} .
\]
For $\Gamma$ the multiplication of scalars (the tensor $T^F$), $\#Z(\FF_p)=P_g(p^f)$ and
\[
\AR_{\FF_p}(T^F)=2k-f\Big\lfloor\frac k{2f}\Big\rfloor-\frac{\log\kappa_{k/f}}{\log p}+O(p^{-f}),\qquad \GR(T^F)=2k-\Big\lfloor\frac k2\Big\rfloor .
\]
Consequently the limit points of $(\AR_{\FF_p}(T^F))_p$ are the numbers $2k-f\lfloor k/(2f)\rfloor$, $f\mid k$, and the value for $f$ is the limit along the set of primes of residue degree $f$, which has natural density $\varphi(f)/k$.
\end{theorem}

\begin{proof}
Since $p$ is unramified, $\cO_F/p\cO_F\cong\prod_{\mathfrak p\mid p}\cO_F/\mathfrak p\cong\FF_{Q}^{\,g}$, the product over the $g=k/f$ primes above $p$ \cite[Chapter~I, \S8 and \S9]{Neukirch}. The Galois group permutes the primes above $p$ transitively \cite[Chapter~I, Proposition~9.1]{Neukirch}, and since it is cyclic, generated by $\sigma$, the stabiliser of $\mathfrak p$ is the decomposition group $\langle\sigma^g\rangle$ of order $f$. Number the primes $\mathfrak p_j=\sigma^{-j}(\mathfrak p_0)$, $j\in\ZZ/g$. The automorphism of $\cO_F/p$ induced by $\sigma$ maps the factor $\cO_F/\mathfrak p_{j+1}$ to $\cO_F/\mathfrak p_{j}$; on coordinates, $\sigma(w)_j$ is obtained from $w_{j+1}$ by a field isomorphism, and $\sigma^g$ acts on each factor as a generator of the decomposition group, which acts on $\cO_F/\mathfrak p\cong\FF_Q$ as a generator of $\Gal(\FF_Q/\FF_p)$ \cite[Chapter~I, Proposition~9.4]{Neukirch}. Choosing the identifications of the factors with $\FF_Q$ compatibly along the cycle, $\sigma$ becomes $(w_0,\dots,w_{g-1})\mapsto(w_1,\dots,w_{g-1},\rho(w_0))$ with $\rho$ a field automorphism, exactly as in Lemma~\ref{lem:tensorfields}. The counting argument of Theorem~\ref{thm:chaincount} used only this structure, so it gives the formula for $\#Z(\FF_p)$. The asymptotics follow as in Theorem~\ref{thm:Tk}, with $Q=p^f$ in place of $e^{k/g}$: $\AR=4k-\log_p P_g(p^f)=4k-f(2g+\lfloor g/2\rfloor)-\log_p\kappa_g+O(p^{-f})$ and $fg=k$. The geometric rank over $\CC$ (or $\Qbar$) is computed in the split model $\cO_F\otimes\Qbar\cong\Qbar^k$, where $\sigma$ is the cyclic shift; the proof of Theorem~\ref{thm:chainGR} applies verbatim over any algebraically closed field. Finally, by the Chebotarev density theorem (for abelian $F$ already a consequence of Dirichlet's theorem, since $F$ lies in a cyclotomic field), the primes whose Frobenius has order $f$ have density $\#\{x\in\ZZ/k:\ \mathrm{ord}(x)=f\}/k=\varphi(f)/k$ \cite{StevenhagenLenstra}, \cite[Chapter~3]{SerreNXp}.
\end{proof}

\begin{corollary}[The Gaussian integers]\label{cor:gauss}
Let $T$ be the integral $4\times4\times4$ tensor $B((\lambda,\gamma),(u,v))=(\lambda v,\lambda u+\gamma\bar v)$ on $\ZZ[i]^2\times\ZZ[i]^2$, written in the basis $1,i$. For every odd prime power $e$,
\[
\#Z(\FF_e)=\begin{cases}3e^4-2e^2,& e\equiv3\pmod4,\\ 2e^5+3e^4-6e^3+2e^2,& e\equiv1\pmod4.\end{cases}
\]
Hence $\AR_{\FF_p}(T)\to4$ along $p\equiv3\pmod 4$ and $\AR_{\FF_p}(T)\to3=\GR(T)$ along $p\equiv1\pmod4$, and $\lim_p\AR_{\FF_p}(T)$ does not exist.
\end{corollary}

\begin{proof}
$\ZZ[i]\otimes\FF_e=\FF_e[X]/(X^2+1)$ is the field $\FF_{e^2}$ if $-1$ is not a square in $\FF_e$, that is if $e\equiv3\pmod4$, and is $\FF_e\times\FF_e$ otherwise; in both cases complex conjugation induces the nontrivial automorphism, respectively the swap of the factors. The two counts in the proof of Theorem~\ref{thm:T2} used only this structure.
\end{proof}

\begin{example}[A cubic example]\label{ex:cubic}
Let $F=\QQ(\zeta_7+\zeta_7^{-1})$, the cyclic cubic field of discriminant $49$, with $\cO_F=\ZZ[\eta]$, $\eta^3+\eta^2-2\eta-1=0$, and $\sigma(\eta)=\eta^2-2$. For $p\ne7$, $p$ splits completely if $p\equiv\pm1\pmod7$ and is inert otherwise. Theorem~\ref{thm:primes} gives
\[
\#Z_{T^F}(\FF_p)=\begin{cases}P_3(p),& p\equiv\pm1\pmod 7,\\ 3p^6-2p^3,& \text{otherwise},\end{cases}
\]
so $\AR_{\FF_p}(T^F)\to5=\GR(T^F)$ on a set of primes of density $1/3$ and $\to6$ on a set of density $2/3$. We checked both formulas by direct enumeration for $p=2,3,5,13$ (Section~\ref{sec:comp}).
\end{example}

\begin{remark}
The phenomenon is the arithmetic counterpart of Theorem~\ref{thm:periodic}: there the relevant datum is the conjugacy class of $\Frob^m$ acting on the top components, here it is the Frobenius at $p$ acting on the geometric components of the reduction, which is governed by Chebotarev's theorem. Serre's book \cite{SerreNXp} develops the general theory of the functions $p\mapsto\#X(\FF_p)$ for schemes $X$ over $\ZZ$; Corollary~\ref{cor:gauss} is perhaps the simplest instance in which this changes the leading exponent of the zero count of a bilinear map, and with it the analytic rank.
\end{remark}
\section{Higher order}\label{sec:higher}

For a $d$-tensor $T\colon(\Fq^{n_1})\times\dots\times(\Fq^{n_{d-1}})\to\Fq^{n_d}$ (a multilinear map) the analytic rank over $E$ is $\sum_{i<d}n_i-\log_{|E|}\#Z(E)$ with $Z(E)$ the set of zeros of the map, and the geometric rank is the codimension of the zero variety \cite{KMZ,ChenYe}. The results of Sections~\ref{sec:strat}--\ref{sec:period} hold for multilinear maps with the same proofs, with two changes: Theorem~\ref{thm:strat} used bilinearity, and in Remark~\ref{rem:quant} and Proposition~\ref{prop:explicitjump} the degree bound $\deg Z\le2^c$ becomes $\deg Z\le(d-1)^c$, since $Z$ is cut out by $c$ forms of degree $d-1$; Theorem~\ref{thm:periodic} and Theorem~\ref{thm:dichotomy} only use that the zero variety is defined over $\Fq$ and the character identity of Lemma~\ref{lem:bias}, both of which hold in every order \cite[eq.~(1)]{Lovett}. In particular: the analytic rank of a $d$-tensor converges if and only if a top-dimensional geometric component of its zero variety is defined over $\Fq$, and it always converges along the divisibility-directed system.

\begin{theorem}\label{thm:orderd}
For $d\ge4$ let $T^{(d)}$ be the order-$d$ tensor
\[
T^{(d)}(x,y,w_1,\dots,w_{d-3})=B(x,y)\otimes w_1\otimes\dots\otimes w_{d-3}\in\Fq^{4}\otimes(\Fq^4)^{\otimes(d-3)},
\]
with $B$ the bilinear map of $T_2$ and $w_j\in\Fq^4$. Its inputs all have dimension $4$ and its output has dimension $4^{d-2}$. Then $\GR(T^{(d)})=3$, and with $e=q^m$:
\begin{enumerate}
\item for odd $m$, $\AR_{\Fqm}(T^{(d)})\ge4-\log_e d$;
\item for even $m$, $\AR_{\Fqm}(T^{(d)})\le3-\log_e2-(d-3)\log_e(1-e^{-4})$.
\end{enumerate}
So the analytic rank of $T^{(d)}$ oscillates, with limit points $3$ and $4$.
\end{theorem}

\begin{proof}
A tensor product of vectors vanishes iff one factor does, so the zero set is $\{B(x,y)=0\}\cup\bigcup_j\{w_j=0\}$. Let $P=(1-e^{-4})^{d-3}$ be the probability that all $w_j$ are nonzero. Then
\[
\bias=\frac{\#Z(\Fqm)}{e^{8+4(d-3)}}=(1-P)+P\cdot\bias_{\Fqm}(T_2).
\]
For odd $m$, $1-P\le(d-3)e^{-4}$ and $\bias(T_2)=(3e^4-2e^2)/e^8\le3e^{-4}$ (Theorem~\ref{thm:T2}), so $\bias\le de^{-4}$. For even $m$, $\bias(T_2)=e^{-3}(2+3e^{-1}-6e^{-2}+2e^{-3})\ge2e^{-3}$, so $\bias\ge2Pe^{-3}$. Over $\Fb$ the components of the zero set are $\{w_j=0\}$, of codimension $4$, and $Z_{T_2}\times\A^{4(d-3)}$, of codimension $3$; so $\GR=3$. The top components are $C_i\times\A^{4(d-3)}$, swapped by Frobenius.
\end{proof}

\begin{remark}
For $d=4$ the tensor has inputs of dimension $4,4,4$ and output of dimension $16$, while Tanaka's smallest example of order four has inputs of dimension $225$ \cite{Tanaka}. The same construction applies to any oscillating $3$-tensor $T$ of format $(a,b,c)$, provided the auxiliary vectors $w_j$ have dimension larger than $\min(a,b,c)$: then the components $\{w_j=0\}$ have codimension larger than every limit point of $\AR(T)$, they contribute $O(e^{-\min(a,b,c)-1})$ to the bias, and the order-$d$ tensor has the same geometric rank and the same function $\delta$ as $T$. For $T_k$ one takes $w_j\in\Fq^{2k+1}$.
\end{remark}

\begin{remark}[Comparison with the hypergraph construction]
Tanaka's tensors realise an integrality gap between fractional and integral vertex covers of $s$-partite hypergraphs; for $s=2$ this gap vanishes by K\H{o}nig's theorem \cite{Konig}. The tensors $T_k$ realise a gap of a different kind: the fractional cover of a Frobenius cycle by alternating sites, against the only rational covers, which are invariant under rotation. The non-monomial coupling $\lambda u+\gamma\sigma(v)$ is what allows a gap in order three (Proposition~\ref{prop:anatomy}(2) and Corollary~\ref{cor:monomial}).
\end{remark}
\section{Independent numerical checks}\label{sec:comp}

All theorems in this paper have written proofs; the computations below check finitely many instances of the closed formulas by a method that does not use them. We realised $\FF_{p^n}$ by polynomial arithmetic, built each tensor over $\FF_p$ from its description (for the chains, from the multiplication table of $\FF_{p^k}$ in a polynomial basis and the Frobenius $a\mapsto a^p$; for the integral examples, from the multiplication tables of $\ZZ[i]$ and $\ZZ[\eta]$ reduced mod $p$), and evaluated \eqref{eq:countrank} by summing $|E|^{b-\operatorname{rank}M(x)}$ over all $x\in E^a$, with ranks computed by Gaussian elimination over $E$. Every count agreed with the formula.

\begin{center}
\small
\begin{tabular}{@{}p{3.2cm}p{5.3cm}p{3.3cm}@{}}
\toprule
tensor & fields & formula checked\\
\midrule
$T_2$ & $\FF_{2^m}$, $1\le m\le6$; $\FF_{3^m}$, $m\le3$; $\FF_{5^m}$, $m\le2$ & Theorem~\ref{thm:T2}\\
$T_3$ & $\FF_{2^m}$, $1\le m\le4$ ($g=1,3$) & Theorem~\ref{thm:Tk}(1)\\
$T_4$ & $\FF_{2^m}$, $m\le2$; $\FF_{3^m}$, $m\le2$ ($g=1,2$, intermediate) & Theorem~\ref{thm:Tk}(1)\\
$T_5$, $T_6$ & $\FF_2$; and $T_6$ over $\FF_4$ ($g=2$, intermediate) & Theorem~\ref{thm:Tk}(1)\\
$T_{\Gamma,k}$, $\Gamma=$ dot product on $\Fq^2$ & $k=2$: $\FF_{2^m}$, $m\le3$; $k=3$: $m\le2$ & Theorem~\ref{thm:chaincount}\\
$\ZZ[i]$ tensor & $\FF_p$, $p=3,5,7,11,13$ & Corollary~\ref{cor:gauss}\\
$\ZZ[\eta]$ tensor & $\FF_p$, $p=2,3,5$ (inert), $13$ (split) & Example~\ref{ex:cubic}\\
$2\times2\times n$ types & $\FF_{2^m}$, $1\le m\le6$, all $11$ types & Theorem~\ref{thm:types}\\
\bottomrule
\end{tabular}
\end{center}

For the dot-product chain, $c_x=N_v=2$, $N_u=1$ and $z_\Gamma(L)=Q^3+Q^2-Q$; for example the count over $\FF_{2^3}$ for $k=2$ is $17293312$, and over $\FF_4$ for $k=3$ it is also $17293312$ (both have $g=1$ and $Q=2^6$). A separate direct enumeration listed the $67$ subspaces of $M_2(\FF_2)$, found $11$ orbits under $R\mapsto PRQ$, and computed $\Sigma_R(2^m)$ for $m\le6$; the values are
\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
type & $m=1$ & $2$ & $3$ & $4$ & $5$ & $6$\\
\midrule
R1 & 6 & 28 & 120 & 496 & 2016 & 8128\\
B3 & 5 & 19 & 71 & 271 & 1055 & 4159\\
B1, B2 & 10 & 76 & 568 & 4336 & 33760 & 266176\\
G & 9 & 49 & 225 & 961 & 3969 & 16129\\
W & 8 & 40 & 176 & 736 & 3008 & 12160\\
A & 7 & 49 & 127 & 961 & 2047 & 16129\\
H1 & 16 & 160 & 1408 & 11776 & 96256 & 778240\\
H2 & 14 & 124 & 1016 & 8176 & 65504 & 524224\\
F & 28 & 496 & 8128 & 130816 & 2096128 & 33550336\\
\bottomrule
\end{tabular}
\end{center}
These are the numbers $\#Z(\FF_{2^m})$ for $n=d$, in agreement with Theorem~\ref{thm:types}. The values for the integral tensors are, for instance, $\#Z(\FF_{13})=815425=2\cdot13^5+3\cdot13^4-6\cdot13^3+2\cdot13^2$ for $\ZZ[i]$ ($13\equiv1\bmod4$) and $\#Z(\FF_{13})=532686817=P_3(13)$ for $\ZZ[\eta]$ ($13\equiv-1\bmod7$).
\section{Open problems}\label{sec:open}

\begin{question}[The constant]\label{q:C3}
Determine $C_3(q)=\sup_T\AR_{\Fq}(T)/\GR(T)$ over $3$-tensors. We know $4/3\le C_3(q)\le2$ and $C_3(q)\ge C_3(q^k)$. Does $C_3(q)$ depend on $q$? Can a construction that is not a gated chain beat $4/3$? Theorem~\ref{thm:barrier} shows that gated chains cannot, unless the coupling $\Gamma$ itself already does.
\end{question}

\begin{question}[Slice rank]\label{q:SR}
Determine the optimal constant $c_3$ in $\SR_{\Fq}(T)\le c_3\SR_{\Fb}(T)$ for $3$-tensors over finite fields. Corollary~\ref{cor:SRratio} shows $4/3\le c_3\le3/2$. The analogous question for $\SR_{\Fq}(T)\le c_3'\GR(T)$ has $4/3\le c_3'\le3$ \cite[Theorem~3.1]{CohenMoshkovitzBilinear}.
\end{question}

\begin{question}[Rational nonlinear top components at fixed $q$]\label{q:nonlinear}
If $T$ has a rational top component, Theorem~\ref{thm:dichotomy} gives $\AR_{\Fqm}(T)\le\GR(T)+O(q^{-m/2})$, with a constant depending on $T$; if the component is a product of linear spaces, Theorem~\ref{thm:product} gives $\AR_{\Fqm}(T)\le\GR(T)$ exactly. Is there a uniform bound $\AR_{\Fq}(T)\le\GR(T)+o(1)$, for fixed $q$ (in particular $q=2$), over all tensors with a rational top component? A rational top component with few $\Fq$-points, for example a kernel bundle over a hypersurface with no nonzero $\Fq$-points, is the obvious candidate for a counterexample.
\end{question}

\begin{question}[Amplitude]\label{q:amp}
For an oscillating $3$-tensor, is $\limsup_m\AR_{\Fqm}(T)-\liminf_m\AR_{\Fqm}(T)\le\GR(T)/3$? The family $T_k$ attains amplitude $\lfloor k/2\rfloor$ with $\GR=2k-\lfloor k/2\rfloor$, so the ratio is exactly $1/3$ for even $k$; Corollary~\ref{cor:amplitude} only gives the bound $\min(a,b,c)-\GR(T)$.
\end{question}

\begin{question}[Realisable patterns]\label{q:patterns}
Which functions $\delta\colon\ZZ/N\to\ZZ_{\ge0}$ arise as in Theorem~\ref{thm:periodic}? Necessary conditions: $\delta(m)$ depends only on $\gcd(m,N)$, $\delta(N)=0$, and $\delta$ is non-increasing along divisibility. The set of realisable functions is closed under addition (Corollary~\ref{cor:directsum}). For an odd prime $p$, $T_p$ realises $\delta=\frac{p-1}2\cdot[p\nmid m]$. Is $\delta=[p\nmid m]$ realisable for every odd prime $p$, or more generally is every function satisfying the necessary conditions realisable?
\end{question}

\begin{question}[Characterisation]\label{q:char}
Give an intrinsic criterion on $T$, for instance in terms of its three two-slot slice ranks or of its minimising strata, for the existence of a rational top component. Theorems~\ref{thm:gr2}, \ref{thm:sides} and~\ref{thm:product} are sufficient conditions; Proposition~\ref{prop:anatomy} shows that linearity of the minimising strata is not enough.
\end{question}

\begin{question}[Prime-varying limits]\label{q:primes}
Theorem~\ref{thm:primes} shows that the limit points of $\AR_{\FF_p}(T)$ over primes can be any of the values $2k-f\lfloor k/(2f)\rfloor$. Is the set of limit points of $(\AR_{\FF_p}(T))_p$, for an integral tensor $T$, always the set of values of a function on the Galois group of a finite extension of $\QQ$, constant on conjugacy classes, as the analogy with Theorem~\ref{thm:periodic} suggests? This would follow from a version of Lemma~\ref{lem:pieces} over $\ZZ[1/M]$ together with the Chebotarev density theorem, in the spirit of \cite[Chapter~9]{SerreNXp}.
\end{question}

\end{document}